\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,graphicx,etoolbox}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[dvipsnames]{xcolor}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\cC}{\mathcal C}\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}\newcommand{\one}{\mathbf1}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Irr}{Irr}\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\tr}{tr}

\makeatletter
\renewcommand{\@pnumwidth}{2.3em}
\renewcommand{\@tocrmarg}{3.3em}
\makeatother
\numberwithin{equation}{section}
\hypersetup{bookmarksnumbered=true,bookmarksdepth=2}
\usepackage{fancyhdr}
\allowdisplaybreaks[2]
\definecolor{deep}{HTML}{12344A}
\definecolor{teal}{HTML}{086960}
\hypersetup{linkcolor=teal,urlcolor=teal,citecolor=teal,pdfauthor={Sébastien Palcoux},pdftitle={New rank-eight fusion categories from new supertransitive subfactors}}

\newcommand{\Bxx}{\mathcal B_{27}}
\newcommand{\Qx}{\mathcal Q_{16,\mathrm R}}
\newcommand{\Qa}{\mathcal Q_{10,\mathrm R}}
\newcommand{\Qn}{\mathcal Q_{17,\mathrm N}}
\newcommand{\Sx}[1]{\mathcal S_{#1}}
\newcommand{\diagfigure}[2]{\begin{center}\href{\ghbase/blob/\ghrev/\ghdir/figures/#1.pdf}{\includegraphics[width=0.81\linewidth,height=42mm,keepaspectratio]{figures/#1}}\\[-2pt]{\small\sffamily\href{\ghbase/blob/\ghrev/\ghdir/figures/#1.svg}{\color{deep}#2}}\end{center}}

\title{\color{deep}New rank-eight fusion categories\\from new supertransitive subfactors}
\newcommand{\ghbase}{https://github.com/sebastienpalcoux/grothendieck-ring-classification}
\newcommand{\ghrev}{304f04f6e7c2c1071755376e9f62802caae6c91e}
\newcommand{\ghdir}{manuscripts/revised/rank8-subfactors}
\newcommand{\assetbase}{\ghbase/blob/\ghrev/\ghdir}
\newcommand{\supp}[2]{\href{\assetbase/verification/#1}{#2}}
\newcommand{\codefile}[1]{\supp{#1}{\texttt{#1}}}
\author{S\'ebastien Palcoux}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}

\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\begin{document}
\maketitle
\begin{abstract}
We construct seven irreducible finite-depth subfactors whose
even parts realize eight pairwise nonisomorphic rank-eight
Grothendieck rings. We give the principal and dual principal
graphs and all the fusion rules. Four constructions split
alternating words by a calculation on paths. Three more use
Q-systems in two of the resulting even categories.
We recover both actions on the simple odd bimodules by
factoring Gram matrices. Pivotal rotation and traces of
commutators distinguish the possible dual rings.
We determine the Morita equivalence relation on the eight
models. The four classes have sizes $3,3,1,1$, and one
triple includes a category with a noncommutative ring.
\end{abstract}

\section{Seven inclusions}
The smallest index here is $4+\sqrt2$. At this index the two even
categories have the same rank and global dimension, but the largest
multiplicity rises from four on one side to ten on the other. How can
one see this difference directly from a construction? A graph describes
tensoring by one generating bimodule. We put maps on its path spaces and
split the resulting tensor products. The sizes of the individual spaces
in each simple summand then give \emph{all} fusion coefficients.

\begin{theorem}\label{thm:main}
There are irreducible finite-index inclusions of $\mathrm{II}_1$ factors
with the principal graph pairs of Figures~\ref{fig:b}--\ref{fig:s3}
and the following data. The symbols name the based rings in
Appendix~\ref{sec:tables}. The odd rank counts simple bimodules of one
orientation.
\begin{center}
\small\renewcommand{\arraystretch}{1.14}\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cl r cccc@{}}
\toprule
Figure & Jones index & Approx. & Principal side & Dual side & Odd rank & Supertransitivity\\
\midrule
\ref{fig:b} & $8\cos^2(\pi/7)$ & 6.493959 & $\Bxx$ & $\Bxx$ & 6 & 5\\
\ref{fig:q} & $4+\sqrt{13}$ & 7.605551 & $\Qx$ & rank 12 & 8 & 4\\
\ref{fig:s} & $4+\sqrt2$ & 5.414214 & $\Sx1$ & $\Sx5$ & 6 & 5\\
\ref{fig:d} & $11+6\sqrt2$ & 19.485281 & $\Sx4$ & $\Sx4$ & 8 & 1\\
\ref{fig:q10} & $12+3\sqrt{13}$ & 22.816654 & rank 12 & $\Qa$ & 6 & 2\\
\ref{fig:q17} & $19+5\sqrt{13}$ & 37.027756 & rank 12 & $\Qn$ & 6 & 2\\
\ref{fig:s3} & $8+5\sqrt2$ & 15.071068 & $\Sx5$ & $\Sx3$ & 6 & 2\\
\bottomrule
\end{tabular*}
\end{center}
All seven inclusions have finite depth. Among their even parts there are
at least eight pairwise tensor-inequivalent rank-eight unitary fusion
categories.
\end{theorem}

The last column gives the largest $r$ for which the inclusion is
$r$-supertransitive. A repeated symbol records equality of fusion rules.
We leave open whether the corresponding even parts are tensor equivalent
and make no uniqueness claim for the standard invariants.

The construction starts with two finite sets of vertices and
matrices of Hilbert spaces between them. A unitary interchange
on paths and a pair of cups give a candidate generator.
The issue is whether its alternating powers have further simple
summands. Lemma~\ref{lem:test} reduces this question to a finite
spanning test. Applying the test at each of the two roots
determines both even categories, including which side carries
each fusion table.

For the three inclusions of supertransitivity two we can start
inside these categories. A two-summand algebra determines the
principal side. To recover the dual side we first decompose
all products of two odd bimodules. This leaves very little
freedom in the products of the even ones. In particular we
can determine the noncommutative ring $\Qn$ directly from
the two actions and the transpose signs. The Morita
equivalences linking the constructions are given in
Corollary~\ref{cor:morita}. Proposition~\ref{prop:classes}
uses a second indicator to distinguish two of the models
with identical dimension vectors.

\section{From a connection to an inclusion}\label{sec:criterion}
\subsection{Reading the pictures}
A star marks the unit. Open vertices are even and filled vertices are odd.
The hat on an odd label merely distinguishes it from an even label.
Crossings without a vertex carry no incidence. For a generating
$1$-morphism $L_p$ from sector $p$ to sector $1-p$ put
$L_{1-p}=\overline{L_p}$. Products are written in path order.
For fixed starting sector $p$, the rectangular matrix
\[
 D_p(i,u)=[F_iL_p:F_u]
\]
runs over the even simples at $p$ and the odd simples from $p$ to
$1-p$. Frobenius reciprocity gives $D_p^{\mathsf T}$ on the return
step. In particular $D_pD_p^{\mathsf T}$ is the matrix for right
multiplication by $L_p L_{1-p}$. This is a useful way to find a
candidate graph before one knows the connection. Existence requires
the extra steps below.

\paragraph{An example.}
In Figure~\ref{fig:s}, start with the starred vertex on the first
side. The first step goes to $\widehat0$. From there the two possible
returns end at $0$ and $2$, giving $\one+X_2$. On the opposite side
the return gives $\one+X_1$. At $\widehat2$ on the first graph one
sees all of $3,4,6,7$. The test in Section~\ref{sec:silverpair}
realizes these four summands by four sets of independent path vectors.
Counting paths alone would give no such splitting.

\subsection{The closure test}
We work with finite matrices of Hilbert spaces, equipped with unitary
interchanges with a fixed auxiliary graph on each sector. The block
description is given in Section~\ref{sec:b27}. It gives a
$C^*$-category of intertwiners in each corner, closed under
orthogonal summands. We use the following test in Sections~\ref{sec:b27}--\ref{sec:silverfourth}.

\begin{lemma}\label{lem:test}
The root row of a matrix $F$ is $F(0,-)$ in its starting sector.
Suppose that both units are simple and that $L_0,L_1$ are dual.
For each starting sector $p$, take a finite list of matrices
$F_j^{pq}$ from $p$ to $q$, including the identity at $p$.
Require that the root row of $F_j^{pq}$ consist of one line
in column $j$, with distinct columns for distinct matrices of the
same type $(p,q)$. Suppose its images under paths of interchange blocks
span every fiber, and that the products $F_j^{pq}L_q$ split according
to a connected bipartite graph on the list, with multiplicities.
Then the list gives exactly the simple summands of alternating words
from $p$. For composable matrices,
\begin{equation}\label{eq:root}
           [F_i^{pq}F_j^{qr}:F_k^{pr}]=\dim F_j^{qr}(i,k).
\end{equation}
More generally, if $W$ is a sum of summands of words of
type $(p,q)$, evaluating an intertwiner on a chosen generator
of the root line identifies $\Hom(F_j^{pq},W)$ with $W(0,j)$.
Dually $\Hom(W,F_j^{pq})$ identifies with the linear dual of
$W(0,j)$. We omit sector labels when they are clear.
\end{lemma}
\begin{proof}
An intertwiner acts on the root line and commutes with the path maps.
Its values on the path vectors are thus determined. The endomorphisms
are scalar, and between different positions the root line must map to
zero. The listed decompositions give the conclusion on all words by
induction. Connectivity makes every position occur. Passing to sums
and projections introduces no new simple types, because the endomorphism
algebras of these sums are direct sums of full matrix algebras.
In the root row of $F_i F_j$, only the column $i$ of $F_i$
contributes. The dimension at $k$ gives \eqref{eq:root}.
Both Hom identifications hold for $W$ simple by the root condition
and Schur's lemma, and hence in general by additivity.
\end{proof}

There are two points about this test that matter in a computer-assisted
proof. First, a direct sum of invariant subspaces is verified with
\emph{every} arrow, including arrows not used to choose the bases.
The restricted interchange is an isometry for the induced metric.
Since the total map is onto and carries each direct summand into the
corresponding summand, each restriction is onto. An invertible
intertwiner can be made unitary by polar decomposition. Second, a
nonzero minor after reduction at a good prime certifies a nonzero minor
in characteristic zero. We use reduction to choose paths. All
intertwining identities are tested in the number field itself.

\subsection{Subfactor reconstruction}
In each corner take the full subcategory of sums and summands
of alternating words in $L_0,L_1$, including the empty words.
Dualize each letter in reverse order and extend duality to summands.
Indeed the dual of a projection is an idempotent. Any idempotent
$f$ splits here, since the projection onto its range is the support
projection of $ff^\dagger$ in the finite-dimensional endomorphism algebra.
By Lemma~\ref{lem:test} there are finitely many simple types.
The direct sum of the corners is a unitary multifusion category
with unit $\one_0\oplus\one_1$, generated by $L_0=\one_0 L_0\one_1$
and its dual. The cups below establish rigidity. For reconstruction
we use the canonical spherical dual functor~\cite{Penneys}.
By \cite[Corollary~3.53]{EH} we obtain a finite-depth subfactor
planar algebra. Its modulus exceeds one since $L_0 L_1$ has a
nonunit summand in every case. Thus \cite[Theorem~8]{GJS} gives
a subfactor. Its first relative commutant is
$\operatorname{End}(L_0)=\C$, since the root has a single
neighbor of multiplicity one. Thus the inclusion is irreducible.
Equivalently, it is $1$-supertransitive. Indeed, $P_{1,+}=N'\cap M$
and $P_{1,-}=\operatorname{End}(L_1)$ are both one-dimensional
since $L_1$ is dual to $L_0$.

The projection category recovers the four corners with this generator.
Thus the diagrams given by the closure test are the principal graphs
in the specified order. The two-step dimension is the index
$[M:N]=\dim(L_0)^2=\rho(D_0 D_0^{\mathsf T})$ by the positive
dimension equations. Here $\rho$ denotes the spectral radius.
Odd duality follows from
$[F_i^{pq}F_j^{qp}:\one_p]=\dim F_j^{qp}(i,0)$ by \eqref{eq:root}.

\paragraph{How to reproduce the proof.}
The \supp{README.md}{computational supplement} is part of the proof.
Run \supp{verify.py}{\texttt{python3 verify.py}} in its \href{\ghbase/tree/\ghrev/\ghdir/verification}{verification
directory} with PARI/GP available. It computes the four connections,
checks the three coproducts, determines the actions, and compares
the results with \codefile{actions.json} and \codefile{fusion.json}.
The option \supp{verify.py}{\texttt{--emit}} produces all eight
fusion tables without reading either file. A
\supp{verified-run.txt}{verification log} gives the counts.
The separate \supp{check_exposition.py}{exposition check} compares
the \href{\ghbase/tree/\ghrev/\ghdir/figures}{drawings}, the data in Theorem~\ref{thm:main} and the
$4{,}096$ coefficients decoded from Appendix~\ref{sec:tables}
with the \supp{exposition.txt}{exact results}. Section~\ref{sec:b27} describes the
path algorithm used below.

\section{A unitary construction at multiplicity twenty-seven}
\label{sec:b27}

\begin{theorem}\label{thm:b27}
The based ring $\mathcal B_{27}$ of
Appendix~\ref{sec:tables} is the Grothendieck ring of a
unitary fusion category. The category is generated under
tensor products, finite sums and summands by the
nontrivial summand of a product $L\overline L$ with
\[
                \dim(L\overline L)=8\cos^2(\pi/7).
\]
Before orthonormalization, the interchange matrices and the
splitting maps can be taken over $\Q(\zeta_7)$.
\end{theorem}

Here $L$ goes between two objects of a linear
$2$-category. The starting observation is the small
size of the matrix $I+N_7$, where $N_i$ denotes
multiplication by $X_i$ in Appendix~\ref{sec:tables}.
It admits the factorization
\begin{equation}\label{eq:b27graph}
  I+N_7=HH^{\mathsf T},\qquad
  \begin{array}{c|rrrrrr}
    u& a& b& c& d& e& f\\\hline
    \operatorname{supp} H_{\bullet u}&07&37&1234&12&15&16
  \end{array}
\end{equation}
with entries zero and one. For instance, multiplication
by $X_7$ takes both $X_5$ and $X_6$ to $X_1$.
The last two vertices in the table separate these
two objects. The graph suggests a connection in the
sense of Ocneanu. For background on such constructions
see \cite{KawaFlat,LittleDesert}. We give the category
and the verification of closure directly. In particular
the categorical construction does not require a separate flatness criterion.

\begin{figure}[!htbp]
\centering
\diagfigure{b27-principal}{Principal graph $\cdot$ $\Bxx$}\diagfigure{b27-dual}{Dual principal graph $\cdot$ $\Bxx$}
\caption{Index $8\cos^2(\pi/7)$. Even duality interchanges $5,6$. In the first graph $e$ meets $6$, in the second it meets $5$. Identically labeled odd vertices are dual.}\label{fig:b}
\end{figure}
\subsection{Matrices of spaces}

Use two copies of the fourteen positions, called
sectors $p=0,1$. In either copy $0,\ldots,7$ are
even and $a,\ldots,f$ are odd. On the even positions
write $i^*$ for the transposition $(5,6)$.
In sector zero let $R_0$ have an arrow in each
direction on every edge of $H$. For $R_1$ do the
same after interchanging $5,6$. Use these also
as matrices of Hilbert spaces with one
basis vector per arrow. In what follows, matrix
multiplication is by direct sum and tensor product,
in path order from left to right. We specify
the lengths of the chosen basis vectors below.

A $1$-morphism from $p$ to $q$ consists of a matrix
$X$ of finite dimensional Hilbert spaces together
with a unitary map
\[
                     A_X:XR_q\longrightarrow R_pX .
\]
For arrows $s=(l,m)$ in $R_p$ and $t=(n,o)$ in
$R_q$ write $A_X(s,t):X(l,n)\to X(m,o)$ for
the corresponding block. A morphism between such
matrices is a family of maps on the spaces
intertwining all blocks. The identity matrix has
the evident identification of the two products.
To compose $X$ with $Y$ pass the arrow first
through $Y$ and then through $X$. Thus
\begin{equation}\label{eq:b27tensor}
       [A_{XY}(s,t)]_{k',k}=A_X(s,r)\otimes A_Y(r,t)
\end{equation}
for
$r=(k,k')$, and is zero if the arrow is absent.
If there are parallel arrows from $k$ to $k'$, sum the right
side over their basis labels. This is ordinary composition in a
chosen basis, so the intermediate coordinate functional is the
algebraic dual basis vector even when the basis is not orthonormal.
This description makes associativity with the usual
rebracketing maps immediate. Adjoints of intertwiners
are intertwiners by unitarity. A projection splits
by taking its images, since the unitary carries the
range of the source projection onto the range of
the target projection. The identity at either sector
is simple by connectedness.

\subsection{The two generating matrices}

Let $L_0=L$ go from sector zero to sector one. Its
nonzero spaces are lines, on
\[
        i\longrightarrow u\quad(i^*\in u),\qquad
        v\longrightarrow j\quad(j\in v),
\]
using the supports in \eqref{eq:b27graph} as sets.
Let $L_1=\overline L$ be its transpose in support.
We give one basis vector on each line. To specify
the inner products, put
\[
\begin{gathered}
 \zeta=\exp(2\pi\mathrm i/7),\quad
 A=\zeta+\zeta^{-1},\quad J=1+2(\zeta+\zeta^2+\zeta^4),
 \quad J^2=-7,\\
 x=3+2A,\qquad h=1+x,\qquad \delta=\sqrt h,\\
 d_0=1,\qquad d_7=x,\qquad d_3=x^2-x-1,\qquad
 d_4=d_3-x+1,\\
 d_5=d_6=(d_4-1)/2,\qquad d_1=xd_5,\qquad
 d_2=xd_4-d_1-d_3,\\
 (s_u)=(1,x-1,d_4,(d_1+d_2)/h,d_5,d_5),\\
 (\epsilon_u)=(0,1,0,1,1,1),\qquad
 w_u=s_u h^{\epsilon_u}.
\end{gathered}
\]
The $d_i$ are the positive dimensions of
$\Bxx$ in Appendix~\ref{sec:tables}, as one verifies by multiplication.
Put $\lambda_i=d_i$, $\lambda_u=\delta s_u$.
These are the positive weights on either graph,
satisfying the adjacency equation at $\delta$.
Write $[P]$ for the truth value of $P$. On an
arrow $(l,m)$ of $R_p$ use squared norm
\[
         (\lambda_l\lambda_m)^{1/2}h^{p[l\ {\rm even}]} .
\]
On a line of $L_p$ use this same expression,
multiplied by $h^{\epsilon_u}$ for the odd endpoint
$u$. The choice of arrow lengths is part of the
choice of bases on $R_p$.

Write $K_p=A_{L_p}$. A square is described by
$u,v$ and $i,j$ with $i^*,j^*\in u$, $i,j\in v$.
For each such choice use the following four entries,
where $b=b_{ij;uv}$ and the bar denotes complex
conjugation.
\begin{equation}\label{eq:b27four}
\begin{array}{r|cc|c}
 p & \text{first arrow}&\text{second arrow}&K_p\\\hline
 0&(i,v)&(u,j)&b\\
 1&(j,u)&(v,i)&b w_v/w_u\\
 0&(v,i)&(j,u)&\overline b\, d_j h^{\epsilon_v}/w_u\\
 1&(u,j)&(i,v)&\overline b\,d_i/(h s_u)
\end{array}
\end{equation}
All unlisted blocks vanish.

Here is the complete list of scalars. Use
\[
 b_{ji;uv}=b_{ij;uv},\qquad
 b_{i^*j^*;vu}=b_{ij;uv}w_v/w_u .
\]
In a row with more than one pair the entries
follow the order of the pairs. Write
\[
\begin{aligned}
 m&=A-1,\quad q=9-3A-4A^2,\\
 P&=(10+11A-15A^2+J(-2-A+A^2))/7,\\
 Q&=(10-3A-8A^2+J(2-A))/14 .
\end{aligned}
\]
\begin{equation}\label{eq:b27table}
\begin{array}{c|l|l}
 uv&ij&b_{ij;uv}\\\hline
 aa&00,07,77&-1,\ 1,\ 1/x\\
 ab&77&1/x\\
 bb&77,37,33&-1/x,\ 1,\ 1/d_3\\
 bc&33&h s_b/d_3\\
 cc&11,12,22&m,\ m,\ q\\
   &13,14,23,24&1,\ -1,\ 1,\ 1\\
   &33,34,44&-1/d_3,\ 1,\ 1\\
 cd&11,12,22&
  (-2-2A+3A^2)/2,\ (2A-A^2)/2,\ (10-2A-5A^2)/2\\
 dd&11,12,22&(-3-11A+8A^2)/7,\ -m,\ -q\\
 ce,cf&11&s_c/d_1\text{ for both}\\
 de,df&11&P,\ \overline P\text{ respectively}\\
 ee,ff&11&Q,\ \overline Q\text{ respectively}\\
 ef&11,16,66&1/x,\ 1,\ -1
\end{array}
\end{equation}
In particular the two ends $e,f$ use conjugate
entries on the diagonal.

\begin{lemma}\label{lem:b27dual}
The interchanges are unitary and $L_0,L_1$ are two-sided duals.
\end{lemma}
\begin{proof}
For clarity we give the identities used for
the short calculation. Fix the starting position
$l$ and the ending position $o$ of a square.
Write $K_{nm}=K_p((l,m),(n,o))$, with input path through $n$
and output path through $m$. The two path counts agree.
For $l,o$ even one has
\[
          \sum_m K_{nm}\overline{K_{n'm}}w_m
                         =[n=n']w_n .
\]
For $l,o$ odd the identity is
\[
          \sum_m K_{nm}\overline{K_{n'm}}d_m
              =[n=n']d_n h^{1-2p+\epsilon_l-\epsilon_o}.
\]
These are the column inner products with the
chosen metrics. For instance the first column at
$l=o=0$, $p=0$ gives just $|-1|^2w_a=w_a$.
Both identities follow by substituting
\eqref{eq:b27four}--\eqref{eq:b27table} and
reducing by $1+\zeta+\cdots+\zeta^6=0$.

For the coevaluation into $L_p L_{1-p}$ put
the following coefficients on the two-step loops
from $l$ through $n$ back to $l$. We use zero for an absent loop.
\[
 c_p(l,n)=
 \begin{cases}
     1/(d_l h^{\epsilon_n})&l\text{ even},\\
     h^{p-1}/w_l&l\text{ odd}.
 \end{cases}
\]
For evaluation take $e_p(l,n)=1/c_{1-p}(n,l)$,
and zero off the loops. The two triangle identities
follow. The coevaluation is an intertwiner by
\[
 \sum_{n\to r} c_p(l,n)
     K_p((l,m),(n,r))K_{1-p}((n,r),(l,m'))
                  =[m=m'] c_p(m,r)
\]
for arrows out of $l$ and each admissible $m\to r$
in $L_p$. This again follows by substitution.
The adjoint of the coevaluation is $\delta$ times
the evaluation by the specified metrics, so evaluation
is also an intertwiner. These checks on the $58$
choices of square and their orientations are
\supp{b27.gp\#L71}{\texttt{kcheck}}, \supp{b27.gp\#L94}{\texttt{cupcheck}} and
\supp{b27.gp\#L110}{\texttt{capcheck}} in \codefile{b27.gp}.
\end{proof}

\subsection{Checking closure on fourteen matrices}

We describe the larger calculation. For $X$ from
sector zero to sector $p$, call $X(0,-)$ its root
row. We use the blocks $A_X(s,t)$ as arrows from
the space at $(l,n)$ to the space at $(m,o)$.
Suppose the root row consists of a single line,
at $j$, and the images of one nonzero vector on
this line under paths of arrows span every space.
Then every intertwiner from $X$ is determined by
its value on that vector. In particular $X$ has
scalar endomorphisms. Two such matrices with
different root positions have no nonzero intertwiners.

\begin{lemma}\label{lem:b27closure}
There are matrices $F_j$ with the preceding
properties, one per position, with $F_0$ the
identity. They go from sector zero to sector
$p=[j\in\{a,b,c,d,e,f\}]$, and their products
with $L_p$ have the decompositions
\begin{equation}\label{eq:b27dec}
           F_j L_p\simeq\bigoplus_{k:L_p(j,k)\ne0}F_k .
\end{equation}
On the eight even positions
$\dim F_j(i,k)=N_{ij}^k$ for the ring $\Bxx$ in
Appendix~\ref{sec:tables}.
\end{lemma}
\begin{proof}
We specify \supp{b27.gp}{an exact calculation} that constructs
the isomorphisms, including the identifications on
revisiting a position. Start with the identity and
use the positions $j$ in order
\[
             0,a,7,b,3,c,4,2,1,d,e,f,5,6 .
\]
At each step form $G=F_j L_p$ by
\eqref{eq:b27tensor}. The root row has one line
at each indicated $k$. For every such $k$ perform
the following operations.
\begin{enumerate}
\item Start with the coordinate vector in the root
line at $k$. Apply arrows of $G$ in breadth-first
order, retaining a vector when it is independent
of those already retained at its destination.
For an old $k$ use exactly the paths by which
$F_k$ was originally constructed, including the
empty path. For $F_0$ take the paths in the
identity matrix.
\item Write $U_{k,z}$ for the matrix of these
columns at a pair of positions $z$. Each column
is the value of its path on the original vector,
without row operations. At every $z$ the
concatenation over $k$ is square and invertible.
\item If $k$ is new use these columns as the
basis for the proposed summand. For every arrow
$\alpha:z\to z'$ compute its matrix on that
summand using independent rows of $U_{k,z'}$.
In every case check the entire identity
\[
           A_G(\alpha) U_{k,z}
                        = U_{k,z'} A_{F_k}(\alpha).
\]
For an old summand the rightmost matrix is
already given. This verifies that the isomorphism
in \eqref{eq:b27dec} intertwines every arrow.
\end{enumerate}
All path choices can be made after specialization
to $\zeta=768062$ modulo the prime $1000133$.
Independence after this specialization suffices
for independence over $\Q(\zeta)$. No assertion
of dependence is inferred from reduction.
Spanning follows from the square sizes and
independence in step two. The intertwining
identities in step three are checked over
$\Q(\zeta)$. Thus the column procedure constructs
invariant subspaces, which are given the induced
metrics.

The sums of the dimensions of the spaces of
each $F_j$, in position order, are
\[
\begin{array}{c|rrrrrrrr}
 j&0&1&2&3&4&5&6&7\\\hline
 \sum\dim&14&456&288&218&174&84&84&54\\[2pt]
 j&a&b&c&d&e&f\\\cline{1-7}
 \sum\dim&28&108&444&292&212&212
\end{array}
\]
For example, the step at $c$ uses $1136$
dimensions in total, split as
$456+288+218+174$. The step at $1$ produces
a second copy of the summand $d$ already found
at $2$. The same list of paths gives the intertwiner
for $d$ in each occurrence.

The file \codefile{b27.gp} takes the scalar
table and the supports as its input. It also checks
generation from the root directly in each final
basis. It outputs the eight even matrices of
dimensions. The same calculation with the two sectors exchanged
starts at the opposite root. The two lists of $512$ structure constants agree
entry by entry with the column for $\Bxx$ in Appendix~\ref{sec:tables}.
In both runs the two odd terminal columns are tracked separately.
The driver \codefile{verify.py} compares the two odd pairings with
the identity matrix.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:b27}]
Take at sector zero the full category generated
by $L_0L_1$ under tensor products, finite sums
and summands. By Lemma~\ref{lem:b27dual} it is
rigid, since the generator is self-dual and the
dual idempotent splits. By Lemma~\ref{lem:b27closure}
every power is a sum of the eight even $F_i$.
These have scalar endomorphisms and zero
intertwiners between distinct ones, and each occurs
by the connected graph of \eqref{eq:b27dec}.
Thus the category is finite semisimple with
simple unit. All its operations are those of
unitary matrices of spaces and their intertwiners.
In particular any invertible intertwiner in the
calculation can be made unitary by polar
decomposition.

The root row of $F_iF_j$ has dimension
$\dim F_j(i,k)$ at $k$, which therefore gives its
multiplicity of $F_k$. This proves the required
fusion rules. In particular $L_0L_1=F_0+F_7$
has dimension $1+x=h$. The construction and
all the intertwiner equations used to split
the powers were over $\Q(\zeta)$.
\end{proof}

\section{A unitary construction at index \texorpdfstring{$4+\sqrt{13}$}{4+sqrt(13)}}
\label{sec:q4}

\begin{theorem}\label{thm:q4}
There is a unitary fusion category with
Grothendieck ring $\mathcal Q_{16,\mathrm R}$
of Appendix~\ref{sec:tables}. It is the even category
of a pair of dual $1$-morphisms $L,\overline L$
with
\[
          L\overline L=\one+X_1,\qquad
          \dim(L\overline L)=4+\sqrt{13}.
\]
Before orthonormalization one can use the field
$\Q(z)$, where $|z|=1$ and
$z^4-3z^3+z^2-3z+1=0$.
\end{theorem}

The opposite even part has rank twelve.

\begin{figure}[!htbp]
\centering
\diagfigure{q16r-principal}{Principal graph $\cdot$ $\Qx$}\diagfigure{q16r-dual}{Dual principal graph $\cdot$ rank twelve}
\caption{Index $4+\sqrt{13}$. All even vertices on the principal side are self-dual. On the dual side the even involution is $(3\,4)(10\,11)$. Odd labels match.}\label{fig:q}
\end{figure}
\subsection{Finding the graphs}

The ring has three nonunits of dimension
$3+\sqrt{13}$, with products
\[
 X_i^2=\one+X_i+X_5,\qquad X_i X_j=X_k+X_6
                 \quad(\{i,j,k\}=\{1,2,3\}).
\]
This suggests looking at $\one+X_1$.
Multiplication by it has the factorization
$I+N_1=H H^t$, with $H$ the zero-one matrix
of the sets $U_p$ below. The first column is
forced by the unit row. The two remaining
entries of row five must both occur in rows
six and seven. Rows two and three share a
column with row six. These requirements give
the graph directly.
\begin{equation}\label{eq:q4graphs}
\begin{array}{c|rrrrrrrrrrrr}
 p\text{ or }q&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
 U_p&0&01&2&2&34&156&256&3567\\
 V_q&0&4&01&47&3&2&156&567&25&26&35&36
\end{array}
\end{equation}
Digits in a word are individual neighbors.
To motivate the second graph, use $G$ with
rows $V_q$ and $\tau=(3,4)(10,11)$ on the
twelve row indices. It satisfies
\[
            G^t\tau G=H^tH,\qquad
                  H G^t=H G^t\tau .
\]
These are the two equalities of path counts
needed for the squares below. No existence or
uniqueness of a module category is assumed.

Use the matrices of Hilbert spaces with unitary
interchange maps of Section~\ref{sec:b27}.
In sector zero the even vertices are $p=0,\ldots,7$.
In sector one they are $q=0,\ldots,11$.
Each sector has eight odd vertices $\widehat i$
indexed by $0\le i\le7$. The arrows of $R_0,R_1$
run in both directions on the edges of $H,G$
respectively. The matrix $L=L_0$ from zero to
one has lines on
\[
       p\to\widehat i \quad(i\in U_p),\qquad
       \widehat j\to q\quad(j\in V_{\tau q})
\]
and is zero elsewhere. Take $L_1=\overline L$
on the reversed arrows. Write
\[
 \begin{aligned}
 r&=\sqrt{13},\qquad x=3+r,\qquad h=4+r,\qquad
 z+z^{-1}=(3-r)/2,\qquad \eta=-1-z,\\
 (d_p)&=(1,x,x,x,h,18+5r,19+5r,21+6r),\\
 (t_i)&=(1,2+r,x,x,1,8+2r,8+2r,2+r),\qquad
                  f_q=\sum_{i\in V_q}t_i .
 \end{aligned}
\]
The positive graph weights are $d_p,f_q$ at the
even vertices and $\sqrt h\,t_i$ at the odd vertices
with adjacency eigenvalue $\sqrt h$.

\subsection{The coefficients}

For each line choose a basis vector. The squared
norms, in each direction for an edge, are
\[
\begin{array}{c|cc}
 \text{edge in the indicated direction}
                 &\text{forward}&\text{reverse}\\\hline
 L_0(p,\widehat i)&w_{pi}&h d_p t_i/w_{pi}\\
 R_0(p,\widehat i)&a_{pi}&d_p t_i/a_{pi}\\
 R_1(\widehat i,q)&g_{qi}&h f_q t_i/g_{qi}\\
 L_0(\widehat i,q)&u_{\tau q,i}&f_q t_i/u_{\tau q,i}
\end{array}
\]
The reverses of the $L_0$-lines are in $L_1$.
The parameters are one except as follows, using
$\mathrm a,\mathrm b$ for $10,11$ in two-digit
indices and $b_*=(2241-621r)/4$. In particular $b_*>0$ since
$2241^2-13\cdot621^2=8748$.
\[
\begin{array}{c|ccccc}
 & 2+r& (1+r)/2&3+r&1+r&b_*\\\hline
 w&44,55,65\\
 a&43,55,65\\
 g&14,65,92,\mathrm a5,\mathrm b6&20&61&75,76&
                      \mathrm a3,\mathrm b3\\
 u&65,92&20&61&75,76,\mathrm a3,\mathrm b3
\end{array}
\]

For each $p,q$ take the row indices
$i\in U_p\cap V_q$ and column indices
$j\in U_p\cap V_{\tau q}$, both increasing.
In this table and in Section~\ref{sec:silverpair}, rows $i$ index
input paths and columns $j$ index output paths. Thus the block acting
on column vectors is the transpose of $(b_{pqij})_{i,j}$.
Each continuation line gives the next row. Omitted nonempty
blocks are singletons with entry one.
{\small
\[
 \begin{array}{cc|l}p&q&(b_{pqij})\text{ in row order}\\\hline
1&2&(3-r)/4,\quad 3/2\\
&&(-1+r)/4,\quad (-3+r)/4\\
3&8&z\\
3&9&z^{-1}\\
4&1&2+r\\
4&10&(33-9r)/4\\
4&11&(33-9r)/4\\
5&6&18-5r,\quad (19-5r)/3,\quad -9+3r\\
&&(-51+15r)/2,\quad (-17+5r)/2,\quad (27-9r)/2\\
&&(33-9r)/2,\quad (103-29r)/18,\quad (-17+5r)/2\\
5&7&(5-r)/2,\quad (7-r)/2\\
&&(-3+r)/2,\quad (-5+r)/2\\
5&10&2+r\\
6&6&1,\quad 0\\
&&0,\quad 1\\
6&7&(2-r)/3,\quad 2\\
&&(-4+2r)/9,\quad (-2+r)/3\\
6&8&\eta((-2+r)/9),\quad (11-r)/18\\
&&\eta((7+r)/6),\quad (-5+r)/6\\
6&9&\bar\eta((-2+r)/9),\quad (1+r)/2\\
&&\bar\eta((-1+5r)/54),\quad (-5+r)/6\\
6&10&-2-r\\
6&11&-1\\
7&6&(5-r)/6,\quad (1+r)/2\\
&&(11-r)/18,\quad (-5+r)/6\\
7&7&(5-r)/2,\quad (-3+r)/2,\quad 5-r\\
&&(-3+r)/2,\quad (5-r)/2,\quad -5+r\\
&&(-3+r)/2,\quad (3-r)/2,\quad -4+r\\
7&8&-1\\
7&10&(33-9r)/4,\quad -21+6r\\
&&-1,\quad 1\\
7&11&(-33+9r)/4,\quad -21+6r\\
&&1,\quad 1\\
\end{array}
\]
}
For example the two indices at $(p,q)=(7,10)$
are $3,5$ on the rows and $3,6$ on the columns.
For the oriented blocks put
\[
          b=b_{pqij},\qquad
          c=\bar b\,\frac{a_{pj}u_{\tau q,j}}
                               {t_j w_{pi}g_{qi}} .
\]
The two interchange maps $K_e=A_{L_e}$ are
specified as follows in the notation of
\eqref{eq:b27tensor}.
\begin{equation}\label{eq:q4blocks}
\begin{array}{c|cc|c}
 e&\text{first arrow}&\text{second arrow}&K_e\\\hline
 0&(p,\widehat j)&(\widehat i,q)& b\\
 1&(q,\widehat i)&(\widehat j,p)& b t_j/(h t_i)\\
 0&(\widehat j,p)&(q,\widehat i)& c f_q\\
 1&(\widehat i,q)&(p,\widehat j)& c d_p
\end{array}
\end{equation}
All other entries vanish. In particular the
only nonreal parameters in the first orientation
are in the four blocks $(3,8),(3,9),(6,8),(6,9)$.

\subsection{Verification}

\begin{lemma}\label{lem:q4dual}
The interchange maps are unitary. The two
$1$-morphisms are two-sided duals.
\end{lemma}
\begin{proof}
There are $81$ admissible squares in the
first orientation, of which $79$ have nonzero
entry. For an edge $l\to n$ of $L_e$ use
the coevaluation coefficient
\[
 c_e(l,n)=
 \begin{cases}
       1/t_i&l=\widehat i,\\
       1/d_p&e=0,\ l=p,\\
       h/f_q&e=1,\ l=q .
 \end{cases}
\]
As before use $1/c_{1-e}(n,l)$ for evaluation.
This gives the triangle identities and the
adjoint of the coevaluation is $h$ times the
evaluation.

Here are the precise finite tests. Write
$W_X(l,n)$ for the squared norm in $X(l,n)$,
and $K_{nm}=K_e((l,m),(n,o))$ for fixed $l,o$.
With $n,n'$ on admissible source paths check
\[
 \sum_m K_{nm}\overline{K_{n'm}}\,
             W_{R_e}(l,m) W_{L_e}(m,o)
     =[n=n'] W_{L_e}(l,n) W_{R_{1-e}}(n,o).
\]
Path counts agree by \eqref{eq:q4graphs} and
the two product identities there. This proves
unitarity. For every pair of arrows $(l,m),(l,m')$
of $R_e$ and edge $(m,o)$ of $L_e$ check
\[
 \sum_n c_e(l,n)K_e((l,m),(n,o))
              K_{1-e}((n,o),(l,m'))
          =[m=m']c_e(m,o).
\]
This is exactly the intertwiner condition.
Both tests use substitution in \eqref{eq:q4blocks}
with $\bar z=z^{-1}$, reducing by the defining
quartic of $z$. See \supp{q4.gp\#L154}{\texttt{kcheck}},
\supp{q4.gp\#L173}{\texttt{cupcheck}} and the additional reverse
test \supp{q4.gp\#L189}{\texttt{capcheck}} of \codefile{q4.gp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:q4}]
Apply the path-basis calculation of
Lemma~\ref{lem:b27closure}. Use the eight even
positions of sector zero and the eight odd
positions of sector one in the order
\[
         0,\widehat0,1,\widehat1,5,\widehat5,\widehat6,
          6,7,\widehat2,\widehat3,\widehat7,2,3,4,\widehat4 .
\]
These label the matrices $F_j$ from sector
zero to sector $e$, the parity of $j$.
For each $j$ form $F_j L_e$. In its root row
there is one line at each neighbor $k$ of $j$
in $H$. Take their individual path spans and
check the intertwiner identities and direct sums
as in that lemma. The totals of the resulting
fiber dimensions are
\[
\begin{array}{c|rrrrrrrr}
 j&0&1&2&3&4&5&6&7\\\hline
 \sum\dim F_j&16&71&69&69&82&346&359&412\\
 \sum\dim F_{\widehat j}&39&173&209&209&39&463&463&173
\end{array}
\]
For instance at $\widehat5$ and $\widehat6$ one
obtains the same three even summands $5,6,7$
of total dimension $1117$. At $\widehat2$ one
obtains $2,3,6$, of total dimension $497$.

In \codefile{q4.gp} the search for paths uses
$z=468380$ modulo $1000037$. Every column is
then evaluated over $\Q(z)$. In particular when
the same summand is reached along a second edge
\supp{q4.gp}{the program} uses the paths of its first occurrence
and checks every intertwiner identity anew in
characteristic zero. Independence of the resulting
square matrices is verified by reduction.
The final root and path tests show that every
$F_j$ has scalar endomorphisms and distinct
positions give disjoint simples. Thus
\[
                   F_j L_e\simeq\bigoplus_{k\sim j} F_k .
\]
By Lemma~\ref{lem:q4dual} and the argument concluding
Section~\ref{sec:b27}, the full even category
generated by $L_0 L_1$ is unitary fusion with
these eight even simples. The root row gives
$[F_i F_j:F_k]=\dim F_j(i,k)$. The $512$ coefficients agree with the column for $\Qx$
in Appendix~\ref{sec:tables}. Reading $L_0L_1=F_0+F_1$ gives the index.

For the reverse shading start at $0$ in sector one, keeping the same
interchange data. The path test in \supp{q4.gp\#L333}{\texttt{dualtest}} of
\codefile{q4.gp} gives twelve even summands and eight odd ones.
The fiber totals in label order are
\[
\begin{array}{c|rrrrrrrrrrrr}
\text{even}&20&20&91&91&91&91&456&456&281&281&281&281\\
\text{odd}&39&173&209&209&39&463&463&173
\end{array}
\]
The even dual pairs are $(3,4)$ and $(10,11)$, as read from the unit
coefficients. The odd pairings are the identity. This gives the second
graph in Figure~\ref{fig:q}.
\end{proof}

\section{Two even parts at index \texorpdfstring{$4+\sqrt2$}{4+sqrt(2)}}
\label{sec:silverpair}

\begin{theorem}\label{thm:silverpair}
The rings $\mathcal S_1$ and $\mathcal S_5$ of
Appendix~\ref{sec:tables} are realized by Morita
equivalent unitary fusion categories. They are the
two even parts of a pair of dual $1$-morphisms
$L_0,L_1$ with
\[
 L_0L_1=\one+X_2,\qquad L_1L_0=\one+X_1,
 \qquad \dim(L_0 L_1)=4+\sqrt2 .
\]
The first equality uses the numbering of $\mathcal S_1$
and the second that of $\mathcal S_5$.
\end{theorem}

\begin{figure}[!htbp]
\centering
\diagfigure{s1}{Principal graph $\cdot$ $\Sx1$}\diagfigure{s5}{Dual principal graph $\cdot$ $\Sx5$}
\caption{Index $4+\sqrt2$. Even dualities are $(6\,7)$ and $(2\,3)(4\,5)$, respectively. Matching odd labels are dual.}\label{fig:s}
\end{figure}
\subsection{Pairing the graphs}

Each ring has a simple $X$ of dimension $3+\sqrt2$,
with $X^2=\one+X+Y$ for a simple $Y$. In the order
$\mathcal S_1,\mathcal S_5$ the pairs $(X,Y)$ are
$(X_2,X_4)$ and $(X_1,X_6)$. This suggests testing
$\one+X$. The two matrices $I+N_X$ admit
factorizations $U U^t,V V^t$, respectively, where
the rows of $U,V$ have the following supports.
\begin{equation}\label{eq:silvergraphs}
\begin{array}{c|cccccccc}
 p\text{ or }q&0&1&2&3&4&5&6&7\\\hline
 U_p&0&5&01&2&12&345&23&24\\
 V_q&0&01&35&45&2&2&12&234
\end{array}
\end{equation}
As in Section~\ref{sec:q4} a digit denotes one
neighbor. What allows us to pair these two graphs
is that the two dualities
$\sigma=(6\,7)$, $\tau=(2\,3)(4\,5)$ satisfy
\[
       U V^t=\sigma U V^t\tau,\qquad
                U^t\sigma U=V^t\tau V .
\]
Both identities follow by intersecting the supports.

Use the convention of \eqref{eq:b27tensor}.
Each sector has eight even vertices $0,\ldots,7$
and six odd vertices $\widehat0,\ldots,\widehat5$.
Take $R_0,R_1$ in both directions on $\sigma U,V$.
The lines of $L_0$ are
\[
    p\to\widehat i\quad(i\in U_p),\qquad
    \widehat j\to q\quad(j\in V_{\tau q}),
\]
and $L_1$ uses the reversed lines. Put
\[
 r=\sqrt2,\quad h=4+r,\quad z=(\sqrt2+\mathrm i\sqrt{14})/4,\qquad
                (t_i)=(1,2+r,5+4r,3+2r,3+2r,2+r).
\]
The even dimensions are $d=Ut$, $f=Vt$. The odd
weights on both graphs are $\sqrt h\,t_i$.

\subsection{A connection with fifty entries}

Use the edge metrics of Section~\ref{sec:q4},
replacing $R_0(p,\widehat i)$ there by
$R_0(\sigma p,\widehat i)$. Thus the forward
squared norms are $w_{pi},a_{pi},g_{qi},u_{qi}$
on $L_0(p,\widehat i)$, $R_0(\sigma p,\widehat i)$,
$R_1(\widehat i,q)$ and $L_0(\widehat i,\tau q)$,
respectively. Their products with the reverse squared
norms are $hd_p t_i,d_p t_i,h f_q t_i,f_q t_i$.
The following are the exceptions to value one, with
indices joined in pairs.
\[
\begin{array}{c|rrrrrrrr}
 &3+r&2r-1&1+r&3-r&2+3r&4-r&7r-7&2+r\\\hline
 w&15,54&53\\
 a&&&54\\
 g&&72&&10&25&35&61\\
 u&&72&&10&&&61&25
\end{array}
\qquad u_{35}=r .
\]
For each $p,q$ form a matrix $b_{pq}$ with increasing
indices
\[
           i\in U_p\cap V_q,\qquad
           j\in U_{\sigma p}\cap V_{\tau q}.
\]
All nonempty matrices are singletons of value one
except the following. Write $\lambda=1-r/2$.
\[
\begin{array}{c|c@{\qquad}c|c}
 pq&b_{pq}&pq&b_{pq}\\\hline
 12&3+r &13&2r-1\\
 21&\frac17\begin{pmatrix}r-3&10-r\\4+r&3-r\end{pmatrix}
 &46&\begin{pmatrix}7-5r&21r-28\\2-r&5r-7\end{pmatrix}\\[4pt]
 47&-1&57&\begin{pmatrix}1&2-r\\r&-1\end{pmatrix}\\[4pt]
 52&\begin{pmatrix}r-1&1\\r&-1\end{pmatrix}
 &53&\begin{pmatrix}1&1\\-r&r-1\end{pmatrix}\\[4pt]
 65&z^2&75&z^{-2}\\
 66&-z&76&-z^{-1}\\
 67&\begin{pmatrix}\lambda z&1+\lambda\\rz/2&-\lambda\end{pmatrix}
 &77&\begin{pmatrix}\lambda/z&1+\lambda\\r/(2z)&-\lambda\end{pmatrix}
\end{array}
\]
For $b=b_{pqij}$ put
\[
                 c=\overline b\,
       \frac{a_{\sigma p,j}u_{\tau q,j}}{t_j w_{pi}g_{qi}} .
\]
Use exactly \eqref{eq:q4blocks} for the four
orientations. Thus $b$ itself takes the path
$p\to\widehat i\to q$ to the path through
$\widehat j$ in the interchange $L_0R_1\to R_0L_0$.

\subsection{Closure on both sides}

\begin{proof}[Proof of Theorem~\ref{thm:silverpair}]
First check the metric and the cup and cap
identities in the proof of Lemma~\ref{lem:q4dual},
with the same coefficients $1/t_i,1/d_p,h/f_q$
for the coevaluations. The block counts in the
two directions are
\[
   22\cdot1^2+7\cdot2^2=50,\qquad
   14\cdot1^2+5\cdot2^2+1\cdot4^2=50 .
\]
The block of order four occurs at $i=j=2$.
The identities are evaluated in \codefile{silverpair.gp}
over $\Q(z)$, using $(2z)^4+6(2z)^2+16=0$
and $\bar z=z^{-1}$. This gives unitary
interchanges and two-sided duals.

For completeness we specify the path calculations
of Lemma~\ref{lem:b27closure} starting from each of
the two sectors. Label the odd positions by $8+i$.
Start with the identity, multiply by the successive
$L_e$ on the right, and take the cyclic subspaces
from the root coordinates of the neighbors.
Process the vertices in the orders
\[
\begin{array}{c|l}
 0&0,8,2,9,4,10,3,6,7,11,12,5,13,1\\
 1&0,8,1,9,6,10,4,5,7,11,12,2,3,13 .
\end{array}
\]
The totals of the fiber dimensions for the resulting
simple matrices are
\[
\begin{array}{c|rrrrrrrr|rrrrrr}
 &0&1&2&3&4&5&6&7&8&9&10&11&12&13\\\hline
 0&14&38&50&110&146&158&170&170&28&84&252&140&140&84\\
 1&14&50&98&98&110&110&146&230&28&84&252&140&140&84 .
\end{array}
\]
For example, multiplying position $10$ on
side zero gives $3,4,6,7$, of total size $596$,
and on side one gives $4,5,6,7$, also of size $596$.

Use $2z=450569\bmod1000183$ to select paths.
Every intertwiner equality is checked over the
number field, including the equality in the old
path basis whenever a summand recurs. The determinants
of the concatenated inclusions are nonzero by
reduction. The single root lines and generation by the path
vectors give simplicity and disjointness on each
side. The neighbor rule proves closure, as in
Section~\ref{sec:b27}.

For the even positions read the products at
the root by $[F_i F_j:F_k]=\dim F_j(i,k)$.
The $512$ coefficients on each side are precisely
those of $\Sx1$ and $\Sx5$ in Appendix~\ref{sec:tables},
respectively. Positions $8$ on the two sides
are the given duals. Thus the even parts are
unitary fusion categories with the stated rings
and the intervening six simples give the Morita
equivalence.
\end{proof}

\section{A signed cup and a double edge}
\label{sec:silverfourth}

\begin{theorem}\label{thm:silverfourth}
There is a unitary realization of $\mathcal S_4$.
It has an indecomposable module category of rank eight
with a simple object of internal end
$\one+X_2+X_3$.
\end{theorem}

\begin{figure}[!htbp]
\centering
\diagfigure{s4}{Common principal and dual principal graph $\cdot$ $\Sx4$}
\caption{Index $11+6\sqrt2$. In the common drawing the even and odd involutions are both $(2\,3)(4\,5)$. The two copies of vertex $7$ are joined by two edges.}\label{fig:d}
\end{figure}
\subsection{The choice of a generator}

Write $A=N_1$ for the matrix of multiplication by $X_1$
in $\mathcal S_4$, with the input indexing rows.
Put $r=\sqrt2$, $h=\sqrt7$. We have
\[
\begin{split}
 d&=(1,3+r,5+3r,5+3r,5+4r,5+4r,7+5r,11+8r),\\
 X_1^2&=\one+X_2+X_3,\qquad
 X_1^3=3X_1+2X_6+2X_7 .
\end{split}
\]
Here $X_1$ is self-dual and $X_2^*=X_3$. This
suggests looking for the difference of the two
projections onto the dual summands. It should vanish
on the cup and change sign on a half turn. A quarter
turn should therefore have eigenvalue $\mathrm i$
or $-\mathrm i$. We use this observation to give a
small set of coefficients from which a connection can
be recovered by linear equations.

Use two sectors with the same vertices $0,\ldots,7$.
Use $A$ for each of the matrices $R_p$ within a
sector and $L_p$ from sector $p$ to sector $1-p$,
in the notation of \eqref{eq:b27tensor}. The outgoing
lists, in order, are
\begin{equation}\label{eq:s4adj}
       1,\quad023,\quad167,\quad167,\quad567,\quad467,
       \quad23457,\quad2345677 .
\end{equation}
Use one basis vector per arrow, orthogonal on $L_p$.
The two $7\to7$ arrows are loops on $R_p$ and parallel edges
between the two copies of $7$ on $L_p$. Their $2\times2$ Gram
matrix on $R_p$ is determined below. Order the $28$ arrows
lexicographically. Reversal $e\mapsto\bar e$ exchanges the last
two. Put $\epsilon_e=1$ for $e<\bar e$ and $-1$ otherwise.
Write $s(e),t(e)$ for source and target.

\paragraph{Metrics.}
On $L_p$ the squared norm of the vector $e:a\to b$ is
$H_p(e)=d_b m_p(e)$, where $m_p(e)m_{1-p}(\bar e)=1$.
For $e<\bar e$ put $m_p(e)=1$ except in the following
table, with $\rho=(2r-1)/8$.
\[
\begin{array}{c|cc}
 ab & m_0(e)&m_1(e)\\\hline
 36&\multicolumn{2}{c}{(10r-2)/49}\\
 37&\multicolumn{2}{c}{(40-4r)/49}\\
 47&\multicolumn{2}{c}{(7+35r+25h-22rh)/24}\\
 57&\multicolumn{2}{c}{(7+35r-25h+22rh)/24}\\
 45&u&u/\rho\\
 67&v/\rho&v\\
 77&1/\rho&1
\end{array}
\qquad
 u=\frac{35+28r-h-5rh}{96},\quad v=\frac{28-7r}8 .
\]
Positivity follows by substituting
$1.41<r<1.42$ and $2.64<h<2.65$ as bounds in these expressions.
For $L_pL_{1-p}$ use the cup
\begin{equation}\label{eq:s4cup}
           c_a=\sum_{s(e)=a}\frac{\epsilon_e}{d_a}
                       |e\bar e\rangle .
\end{equation}
Then $c_a^*c_a=d_1$. In each zigzag the two
signs are opposite and
$H_p(e)H_{1-p}(\bar e)=d_a d_b$. Taking the negative
adjoint for the cap therefore gives the duality identities.

\subsection{A matrix on paths of length two}

Let $T_{ac}$ be the ordered list of paths of length two
from $a$ to $c$, keeping both loop choices. Use the
same matrices $Q_{ac}$ on these paths for either
starting sector. For paths $vw,ef$ in $T_{ac}$ with
$b=t(e)$ the rotation rule is
\begin{equation}\label{eq:s4rot}
 (Q_{b,t(v)})_{\bar e v,f\bar w}
     =-\mathrm i\,\epsilon_e\epsilon_{\bar w}
             \frac{d_c}{d_b}(Q_{ac})_{vw,ef}.
\end{equation}
The coefficients are in $E=\Q(r,h,\mathrm i)$. The
list \supp{silverfourth.gp\#L43}{\texttt{Seeds}} in \codefile{silverfourth.gp}
gives one coefficient for each of $89$ nonzero orbits.
All other entries vanish. \supp{silverfourth.gp}{The program} adds one to each vertex
label. Each record starts with the arrow numbers $v,w,e,f$ in
$\{1,\ldots,28\}$, followed by two blocks of five integers. A block $(a,b,c,d,m)$
denotes $(a+br+ch+drh)/m$, for the real and imaginary
parts respectively. For instance $Q_{02}=1$,
$Q_{03}=-1$, and
\[
 Q_{16}=\begin{pmatrix}
          (1-5r)/7&(10r-2)/49\\
          1&(5r-1)/7
        \end{pmatrix}.
\]
With the indicated metrics the checks on paths of
length two are
\[
 Q^*=Q,\qquad Qc=0,\qquad
 Q^2=I-cc^*/d_1,\qquad
               \Tr Q_{ab}=(N_2-N_3)_{ab}.
\]
The two projections suggested above are thus
$(Q^2\pm Q)/2$. We verify the full fusion rules
independently by closure below.

\subsection{Linear recovery of the connection}

Write $K_p$ for the interchange $L_p R_{1-p}\to R_p L_p$.
On paths of length three starting in sector $p$, put
\[
     B_p=(K_p\otimes I)(I\otimes K_{1-p}).
\]
Here the tensor product means concatenation, as in
\eqref{eq:b27tensor}. We impose
\begin{equation}\label{eq:s4slides}
        B_p(Q\otimes I)=(I\otimes Q)B_p,\qquad
        B_p(c\otimes I)=I\otimes c.
\end{equation}
The first equation propagates the connection from the
root. We describe the computation to specify the
coefficients without listing two arrays of $422$ entries.

Set $U_n=\{a:(A^n)_{0a}>0\}$, taking $U_{-1}=\varnothing$.
Set the three blocks of $K_0$ starting at $0$ equal
to one. For $n=1,\ldots,7$ the blocks of $K_p$ on
$U_{n-1}$ are known, where $p\equiv n-1\bmod2$.
Use the first equation of \eqref{eq:s4slides} there
as a linear system for $K_{1-p}$ on $U_n$.
Indeed, for fixed $a,b$, hold the final arrow
$f:a\to b$ of the input fixed. Only columns indexed
by $ef$ with $s(e)\in U_n$ occur. The equations have
the same matrix for each choice of $f$. The columns
with $s(e)\in U_{n-2}$ are already assigned and are
retained. In a new homogeneous system choose the free
coordinates as the identity of order $A_{ab}$.
In the system $n=1,a=0,b=1$ normalize instead by
taking the first column of $(K_1)_{11}$ equal to $c_1$.
This is the cup equation at the root.

The routine \supp{silverfourth.gp\#L172}{\texttt{step}} makes these choices using
independent minors, then tests all equations of each
system over $E$. The last two sets $U_6,U_7$ both
contain every vertex. Check both identities
\eqref{eq:s4slides} everywhere, including at the last
vertices. To recover the metrics on $R_p$ start with
the line $0\to1$ in $R_0$ of squared norm one.
Successively for $a\in U_n$, $p\equiv n\bmod2$, pull
the metric of $R_pL_p$ back by each $(K_p)_{ab}$.
For a fixed first arrow $e$ of the input divide the
corresponding principal block by $H_p(e)$. This gives
the metric of the second arrow space in $R_{1-p}$,
a matrix of order two at the loops. Check the full
metric equality for every block with the resulting
assignments. All blocks of $K_p$ are invertible, so
positivity follows from the root by pullback. This
proves unitarity. The second equation of
\eqref{eq:s4slides} now also gives the cap equation
by adjunction.

\subsection{Closure with a double edge}

\begin{proof}[Proof of Theorem~\ref{thm:silverfourth}]
Use \eqref{eq:b27tensor} with the verified interchanges.
For a multiple intermediate arrow one sums over its
individual labels. From sector zero use the procedure
of Lemma~\ref{lem:b27closure}, now recording the
position $j$ of a root line in sector $p$ as $8p+j$.
The order of the steps is
\[
        0,9,2,3,14,15,4,5,6,7,10,11,12,13,1,8 .
\]
There is one modification. On multiplying from $7$ or
$15$, two coordinates at the same position are reached
in the root row. Use both coordinate vectors, in turn,
to start the path calculation. Require that the same
arrow matrices are obtained from the two inclusions
using the same list of paths. Include both sets of
columns in the test of independence and spanning.

The total sizes of the fibers are, for each sector,
\[
             8,\ 28,\ 56,\ 56,\ 64,\ 64,\ 84,\ 132 .
\]
In particular multiplication out of $7$ gives a total
$56+56+64+64+84+2\cdot132=588$.
The intertwiners give the decompositions
\[
      F_{8p+j}L_p\simeq
          \bigoplus_{k=0}^7 A_{jk}F_{8(1-p)+k}.
\]
Here $F_0$ is the identity. Simplicity and pairwise
disjointness in each sector follow from generation by
the single root vector. All indicated equalities are
checked in $E$. For selecting independent rows and path
vectors one can reduce $z=\mathrm i-r_0$ modulo
$1000273$ to $284781$, where $r_0$ is the root of
$y^4-18y^2+25$ with
$r=(13r_0-r_0^3)/10$ and $h=(23r_0-r_0^3)/10$.
The polynomial of $z$ is
\[
           z^8-32z^6+344z^4-512z^2+1936 .
\]
The even words and their summands therefore form a
unitary fusion category, and the odd positions give the
asserted module category. The two-step return from $0$
through $9$ gives $L_0L_1=F_0+F_2+F_3$, the internal end.
Evaluating $F_i F_j$ in the root row gives
$\dim F_j(i,k)$ as the coefficient of $F_k$,
for $0\le i,j,k\le7$. These $512$ coefficients
coincide with the rules of $\Sx4$ in Appendix~\ref{sec:tables}.
Repeating the calculation with the sectors exchanged gives the same
table and the same matrix $A$ on the opposite side. The odd pairing
is the permutation matrix of $(2\,3)(4\,5)$.
\end{proof}

\section{Three subfactors of supertransitivity two}\label{sec:algebras}

There are two ways to continue from the rank-twelve side of
Figure~\ref{fig:q}. Both lead back to rank eight. In one the new ring
is commutative, in the other it has a two-dimensional irreducible
representation. A third construction starts on the $\Sx5$ side of
Figure~\ref{fig:s}.

\begin{theorem}\label{thm:three}
Let $\mathcal U$ be the rank-twelve category of Section~\ref{sec:q4},
with simples $U_i$ in the order used at the second root. Use $X_i$
for the simples on the $\Sx5$ side of Section~\ref{sec:silverpair}.
Each object $A$ below admits a connected Q-system structure giving an
irreducible finite-depth subfactor. In the indicated orientation the
starting category is the principal even part. The dual even part has
the ring in the last column, with the basis of Appendix~\ref{sec:tables}.
\[
\begin{array}{c|cclcc}
 &\text{Figure}&\text{Starting ring}& A&[M:N]&\text{Dual ring}\\\hline
 (\mathrm a)&\ref{fig:q10}&K_0(\mathcal U)&\one+U_8&12+3\sqrt{13}&\Qa\\
 (\mathrm b)&\ref{fig:q17}&K_0(\mathcal U)&\one+U_7&19+5\sqrt{13}&\Qn\\
 (\mathrm c)&\ref{fig:s3}&\Sx5&\one+X_6&8+5\sqrt2&\Sx3
\end{array}
\]
Each inclusion has six simple odd bimodules of either orientation
and is exactly $2$-supertransitive. In (c) the two
possible labelings of the principal side differ by the
duality permutation of $\Sx5$.
\end{theorem}

We construct the algebras here. Section~\ref{sec:dualactions} determines
both graphs and all ordered products from the starting category and
the algebras. In particular, the rank of the dual even part will be
an output of the argument.

\subsection{Why the whole category occurs}
Let $\cC$ denote the starting category and put $A=\one+Z$ in each
case. The square of $Z$ in the order of its own corner has
multiplicities
\begin{equation}\label{eq:squares}
\begin{array}{c|rrrrrrrrrrrr}
     &0&1&2&3&4&5&6&7&8&9&10&11\\\hline
 U_8 &1&0&1&1&1&1&4&3&3&2&2&2\\
 U_7 &1&0&2&2&2&2&10&10&6&6&6&6\\
 X_6 &1&1&1&1&2&2&3&4
\end{array}
\end{equation}
These entries are $\dim Z(i,j)$ at $i$ the label of $Z$, by
\eqref{eq:root}. In the first two rows $U_1$ occurs in $Z^3$,
since $U_1 Z$ is a noninvertible simple. Thus in all three cases
$Z$ is self-dual and generates $\cC$ under tensor products, sums
and summands. For the starting corners the positive dimension vectors are
\begin{equation}\label{eq:startdims}
\begin{aligned}
 \mathcal U\colon\quad &
 (1,1,(3+\sqrt{13})^{[4]},(18+5\sqrt{13})^{[2]},
                         (11+3\sqrt{13})^{[4]}),\\
 \Sx5\colon\quad &
 (1,3+\sqrt2,(5+3\sqrt2)^{[2]},(5+4\sqrt2)^{[2]},
                         7+5\sqrt2,11+8\sqrt2).
\end{aligned}
\end{equation}
Here $x^{[n]}$ denotes $n$ consecutive copies of $x$.
Multiplication with the tables of Sections~\ref{sec:q4}
and~\ref{sec:silverpair} verifies $d_i d_j=\sum_k N_{ij}^k d_k$
for these entries, giving the indicated values of $\dim A$.

For a connected Q-system on $A$, take the two objects $\one,A$
in the bicategory of special bimodules
\cite[\S\S2.2--2.3, Proposition~2.19]{GY}. We use the equivalent
description by ordinary algebraic modules and bimodules. Write
$m_0$ for $A$ as a right module, viewed as an arrow from $\one$
to $A$. It is simple since
$\operatorname{End}_A(A)\simeq\Hom(\one,A)=\C$. We have
$m_0\bar m_0=A$ in $\cC$. In the reverse corner
$\bar m_0 m_0$ is the free bimodule on the unit. Every module
is a summand of a free one, and every bimodule is a summand of
some $\bar m_0 Y m_0$, $Y\in\cC$, by separability. Hence these
two arrows generate the full four corners. This also proves
finiteness, by taking the finitely many simple $Y$. Both units
are simple since $\operatorname{End}_{A\text{-}A}(A)$ is contained
in $\operatorname{End}_A(A)$. Reconstruction as in
Section~\ref{sec:criterion} gives the required inclusion of index
$\dim A$ with dual even category $\cD={}_A\cC_A$.

The $2$-box dimension is $[A^2:\one]=2$. The $3$-box dimension is
$[A^3:\one]=4+[Z^2:Z]$, hence $7,14,7$, respectively.
Changing the initial shading cyclically permutes the alternating
word, so the same counts apply on the other side. The
Temperley--Lieb dimensions are $2,5$ since the indices exceed four.
This proves the supertransitivity assertion.

\subsection{Root coordinates and the two coassociativity equations}
We give the maps for a coalgebra with counit the projection to $\one$.
Take $1$ in the root line of each simple. In the sector of $\mathcal U$
use the auxiliary arrows $q\to\widehat i$ for $i\in V_q$ of
Section~\ref{sec:q4}, followed in each case by the reverse arrow.
Order by $q$ and then $i$. The order of discovery is
\[
 0,\widehat0,2,\widehat1,6,\widehat5,\widehat6,7,8,9,10,11,
 \widehat7,\widehat2,\widehat3,3,4,5,\widehat4,1.
\]
Use the analogous order of arrows for $V$ in
Section~\ref{sec:silverpair} and the second root there.
Use the breadth-first paths of Lemma~\ref{lem:b27closure}, taking
pairs of arrows in lexicographic order, selecting independent vectors
in each fiber at $z=468380\bmod1000037$ for $\mathcal U$ and
$2z=450569\bmod1000183$ for $\Sx5$. All maps below use the actual
paths over the number field, before orthonormalization.

Let $a$ be the label of $Z$. Specify $w:\one\to Z^2$ and
$v:Z\to Z^2$ by a nonzero scalar $c$ on $(0,a,0)$ and a column
$u$ on $(0,a,a)$ respectively. The coproduct is
\[
 \Delta|_{\one}=1_{\one\otimes\one}+w,\qquad
 \Delta|_Z=1_{\one\otimes Z}+1_{Z\otimes\one}+v .
\]
Here and below we use the unit identifications. The only conditions
left by the unit terms are in $Z^3$,
\begin{equation}\label{eq:coassoc}
 (v\otimes1)w=(1\otimes v)w,\qquad
 w\otimes1+(v\otimes1)v=1\otimes w+(1\otimes v)v.
\end{equation}
Taking adjoints gives a haploid algebra. Its pairing obtained by
projecting multiplication to the unit is nondegenerate. On $Z$ this
follows from $w^\dagger\ne0$ and simplicity. Thus it is rigid in
the sense of \cite[Definition~2.14]{CGGH} and is isomorphic as an
algebra to a Q-system by \cite[Theorem~3.2]{CGGH}.

We explain the exact check of \eqref{eq:coassoc}. For a block of a
map into $Z^2$ write the images as matrices $M_g$ with the two
legs as row and column indices, at the successive middle vertices
$g$. To evaluate a map on a basis path, start with its root vector
and apply \eqref{eq:b27tensor} at every pair of arrows $(e,f)$,
\begin{equation}\label{eq:propagate}
 M'_b=\sum_{g,\ \alpha:g\to b}
     A_Z(e,\alpha)\,M_g\,A_Z(\alpha,f)^t .
\end{equation}
Indeed the input basis vector is the specified path from the root,
and the map intertwines the blocks. By Lemma~\ref{lem:test} the
two identities need only be tested at the root. For the first,
divide by $c$ and compare $v(a,0)_a$ on the line $Z(a,0)$ with $u$.
For the second, let $W_g$ be the block of $w(a,a)$ on the unit
line and $V_g(u)$ the map given by the block of $v(a,a)$ at $g$.
These matrices have side lengths from \eqref{eq:squares}, since
$Z$ is self-dual. On $(0,a,g,a)$ the test reads
\begin{equation}\label{eq:blocks}
 W_g+V_g(u)u=
 \begin{cases}
 c&g=0,\\
 uu^t&g=a,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
The notation $V_g(u)u$ means evaluation of a linear map on the
column $u$. Its entries are quadratic in $u$. The routine
\supp{bimodules.gp\#L8}{\texttt{take}} implements \eqref{eq:propagate}.

\begin{figure}[!tbp]
\centering
\href{\assetbase/figures/q10r-principal.pdf}{\includegraphics[width=.97\linewidth,height=74mm,keepaspectratio]{figures/q10r-principal}}\\[-1pt]
{\small\sffamily\href{\assetbase/figures/q10r-principal.svg}{\color{deep}Principal graph $\cdot$ rank 12}}\\[2pt]
{\small\ttfamily 0 1 2 3 3 2 23445 23455 0234 245 1235 345}\\[8pt]\href{\assetbase/figures/q10r-dual.pdf}{\includegraphics[width=.97\linewidth,height=74mm,keepaspectratio]{figures/q10r-dual}}\\[-1pt]
{\small\sffamily\href{\assetbase/figures/q10r-dual.svg}{\color{deep}Dual principal graph $\cdot$ $\Qa$}}\\[2pt]
{\small\ttfamily 0 24 0234 245 245 1345 23345 23455}
\caption{Index $12+3\sqrt{13}$. The even involutions are $(3\,4)(10\,11)$ and the identity, respectively. Matching odd labels are dual. Each word lists the odd neighbors of an even vertex in label order, with repetition for parallel edges.}\label{fig:q10}
\end{figure}

\subsection{The two three-dimensional columns}
For $U_8$ take $r=\sqrt{13}$ and either root $t$ of
\begin{equation}\label{eq:smallroot}
 t^2+s t+\frac{2127+186r}{256}=0,\qquad
 s=\frac{93-21r}{32},\qquad c=\frac{48-3r}{16},
 \qquad u=(t+s,-t,c)^t .
\end{equation}
For $X_6$ take $r=\sqrt2$ and
\begin{equation}\label{eq:s3col}
 c=5r-7,\qquad s=17-12r,\qquad
 u=(c,s,0)^t\quad\text{or}\quad (c,0,s)^t .
\end{equation}
In \codefile{q10.gp} and \codefile{s3.gp}, substitution into the
first test gives $u$ in each case. In \eqref{eq:blocks} all
$51$ entries for $U_8$ and all $37$ for $X_6$ agree, reducing
$t^2$ by \eqref{eq:smallroot}. These are identities over the quartic
fields of the two connections with $t$ adjoined in the first case.

One can find \eqref{eq:smallroot} by taking the six entries of the
symmetric matrix $uu^t/c$ as unknowns in \eqref{eq:blocks}.
The linear system has rank five. On its solution line the entries
in positions $(2,3),(3,3),(2,2)$, numbering from one, are
$-t,c,(-st-(2127+186r)/256)/c$. The corresponding minor gives
the quadratic. The direct tests suffice for existence.

\subsection{The ten-dimensional column}
For $Z=U_7$ normalize $c=1$. Write $v_u$ for the map of root
column $u$. Let $R$ have $j$-th column the component of
$v_{e_j}(7,0)$ at middle vertex $7$, evaluated on the basis of
$Z(7,0)$. Then the first condition in \eqref{eq:coassoc} is
$Ru=u$. By \eqref{eq:propagate},
$R^3=I$, $\tr R=4$ and $\dim\ker(R-I)=6$.
Take basis columns $K$ of this kernel and write $u=Kt$.

With $V_{ig}=V_g(K e_i)$ from \eqref{eq:blocks}, introduce
a symmetric six-by-six matrix $B$ and a scalar $s$. Linearize
the second condition as
\begin{equation}\label{eq:ten}
 \mathbf1_{g=7} K B K^t+\mathbf1_{g=0}s
       -sW_g-\sum_{i,j=1}^6 B_{ij}V_{ig}(K e_j)=0
       \qquad(0\le g\le11).
\end{equation}
The matrix term on the left occurs only at $7$, and the scalar
term only at $0$. We seek $B=tt^t$, $s=1$.

The system has $361$ rows, $22$ columns and rank $18$.
On the kernel use coordinates
$x=(B_{55},B_{56},B_{66},s)^t$ and denote the resulting
matrix by $B(x)$. Take the $\binom62^2=225$ minors of size
two as linear forms in the ten entries $p_{ij}=p_{ji}$ standing
for $x_i x_j$. These forms have rank six. Projection of their
common kernel onto $y=(p_{14},p_{24},p_{34},p_{44})^t$ is an
isomorphism. Define $M_k$ by
\[
          M_k y=(p_{1k},p_{2k},p_{3k},p_{4k})^t .
\]
The four matrices commute and $M_1$ has simple spectrum.
All these calculations are over the quartic field of
Section~\ref{sec:q4}. The functions \supp{q17.gp\#L8}{\texttt{kernel17}}
and \supp{q17.gp\#L42}{\texttt{product17}} in \codefile{q17.gp}
check the ranks, projections, commutators and discriminant.

Choose a common eigenvector $x\ne0$ over $\C$. Since the last
row of $M_k$ is $e_k^t$, $x_4\ne0$. Normalizing to $x_4=1$
gives $M_k x=x_k x$. Thus the inverse projection of $x$ is
$xx^t$. All minors vanish and $B(x)$ is nonzero by the
$g=0$ equation, where $W_0\ne1$. Factor $B(x)=tt^t$.
This proves both equations of \eqref{eq:coassoc}.

In fact there are exactly four isomorphism classes of rigid haploid
algebras on this object in the fixed category $\mathcal U$.
Indeed pass to adjoint coalgebras. Once we normalize the counit,
its identities force the three unit terms of $\Delta$. Rigidity
is equivalent to $c\ne0$. Changing basis by $\one\oplus\alpha 1_Z$
sends $(c,u)$ to $(\alpha^2c,\alpha u)$, so after setting $c=1$
only the sign of $u$ can change. Every normalized solution gives
a point $x$ with $x_4=1$ for which $xx^t$ belongs to the
kernel of the minor equations, hence a common eigenline.
Conversely each of the four eigenlines gives exactly one class,
since the two factorizations of $B(x)$ differ by the residual
sign. This count concerns algebra isomorphisms inside $\mathcal U$.
It leaves open the equivalence of the resulting module categories.

\section{Determining both graphs and the dual ring}\label{sec:dualactions}

We give the computation for Theorem~\ref{thm:three} in a form
that uses the known products only on the principal side.
The key is to use \emph{all} odd vertices at once. Taking only the
vertex adjacent to the unit loses information about the dual
action. Two small traces will distinguish the remaining possibilities.

\subsection{The two actions on the odd vertices}
Let $T_i$ run through the simples of $\cC$, $Y_b$ those of $\cD$,
and $m,n,p,q$ the simple right modules, including $m_0$ above.
Put $Y_0=\one_{\cD}$. Matrices act on rows. Write
\[
 B_{im}=[T_i m_0:m],\quad H_i(m,n)=[T_i m:n],\quad
 K_b(m,n)=[mY_b:n].
\]
Thus $B$ is the principal incidence matrix, and with the matching
odd label on the other side denoting the dual object, the dual
incidence matrix is
\begin{equation}\label{eq:dualinc}
 D_{bm}=[Y_b\bar m_0:\bar m]=K_b(m,m_0).
\end{equation}
In particular the last expression uses a \emph{column} of $K_b$.
Let $N_i(j,k)=[T_iT_j:T_k]$. Rigidity and associativity give
\begin{equation}\label{eq:oddleft}
 (BB^t)_{ij}=[T_i A:T_j],\quad BH_i=N_iB,\quad
 H_{i^*}=H_i^t,\qquad H_jH_i=\sum_k N_i(j,k)H_k .
\end{equation}

\begin{lemma}\label{lem:rearrange}
The matrices $K_b$, read as columns indexed by ordered pairs
$(m,n)$, give the Gram factorization
\begin{equation}\label{eq:realign}
 \sum_b K_b(m,n)K_b(p,q)=\sum_i H_i(m,p)H_i(n,q).
\end{equation}
In this factorization no column vanishes. The first two columns
are $\operatorname{vec}(I)$ and $\operatorname{vec}(B^t B-I)$,
with $Y_1$ temporarily denoting the nonunit summand of $\bar m_0m_0$.
\end{lemma}
\begin{proof}
The left side is $\dim\Hom(\bar m n,\bar p q)$. Move $p$ and
$m$ across the Hom space to obtain $\dim\Hom(p\bar m n,q)$,
and decompose $p\bar m$ to get the right side. If $m_0 Y_b$
were zero, then $\bar m_0m_0Y_b$ would vanish, although it
contains $Y_b$. The $(m_0,m_0)$ diagonal entry in
\eqref{eq:realign} is two, and the unit occurs once.
Finally $(B^tB)_{mn}=[(m\bar m_0)m_0:n]$ by reciprocity.
\end{proof}

The free bimodule $F_i=\bar m_0 T_i m_0$ has multiplicities
\begin{equation}\label{eq:underlying}
 M_{ib}=[F_i:Y_b]=[T_i:m_0Y_b\bar m_0]
       =\sum_n B_{in}K_b(m_0,n)=(BD^t)_{i,b^*}.
\end{equation}
The middle object $m_0Y_b\bar m_0$ is the underlying object of
$Y_b$ in $\cC$. Thus these same two graphs give the restriction
columns in the chosen bases.

\begin{figure}[!tbp]
\centering
\href{\assetbase/figures/q17n-principal.pdf}{\includegraphics[width=.83\linewidth,height=58mm,keepaspectratio]{figures/q17n-principal}}\\[-1pt]
{\small\sffamily\href{\assetbase/figures/q17n-principal.svg}{\color{deep}Principal graph $\cdot$ rank 12}}\\[2pt]
{\small\ttfamily 0 1 2 2 3 3 1223345 0223345 2345 2345 2345 2345}\\[8pt]\href{\assetbase/figures/q17n-dual.pdf}{\includegraphics[width=.83\linewidth,height=58mm,keepaspectratio]{figures/q17n-dual}}\\[-1pt]
{\small\sffamily\href{\assetbase/figures/q17n-dual.svg}{\color{deep}Dual principal graph $\cdot$ $\Qn$}}\\[2pt]
{\small\ttfamily 0 23 234 235 1234 1235 0223345 22334455}
\caption{Index $19+5\sqrt{13}$. The even involutions are $(3\,4)(10\,11)$ and $(4\,5)$, respectively. Matching odd labels are dual. Each word lists the odd neighbors of an even vertex in label order, with repetition for parallel edges.}\label{fig:q17}
\end{figure}

\subsection{A simultaneous sign test}
Use the canonical spherical pivotal structure on the two corners
and the connecting arrows \cite{Penneys}. For a simple in an even
corner write $\nu(X)=0$ if $X\not\simeq X^*$, and otherwise
$\nu(X)=\pm1$ for the transpose sign of a self-duality $f$,
so $f^*J_X=\nu(X)f$ with $J$ the pivotal isomorphism. Here $*$ on
morphisms is the linear dual. Extend $\nu$ additively.

\begin{lemma}\label{lem:rotation}
Put $s_i=\nu(T_i)$ and $t_b=\nu(Y_b)$. Then
\begin{equation}\label{eq:rotation}
 \sum_i s_i H_i=\sum_b t_b K_b .
\end{equation}
Whenever $s_i t_b=-1$, the integer
$\sum_n H_i(m,n)K_b(m,n)$ is even for every $m$.
\end{lemma}
\begin{proof}
For an even object $W$, $\nu(W)$ is the trace of the half-turn
on $\Hom(\one,W W)$. Indeed rigidity identifies it with the
trace of pivotal transposition on bilinear forms on $W$.
Non-self-dual summands give exchanged blocks of trace zero.
On $k$ copies of a self-dual simple the operation is matrix
transpose times its sign, of trace $k$ times that sign.

Take $W=n\bar m$. Cyclic rotation of the first letter carries
the space for $n\bar m n\bar m$ isomorphically to that for
$\bar m n\bar m n$, changing the corner of the unit.
It intertwines the two half-turns, since each half-turn rotates
two successive letters. Explicitly the one-letter map on
$\Hom(\one,PQ)$ goes through $\Hom(P^*,Q)$ to
$\Hom(\one,QP^{**})$ and then uses $J_P^{-1}$. Applying it to a
product of letters is successive application to the letters by
the tensor law for $J$ and the triangle identities.
Thus $\nu(n\bar m)=\nu(\bar m n)$, which is precisely the
$(m,n)$ entry of \eqref{eq:rotation}.

For a self-duality $f$ of $Y_b$ the map
$J_m\otimes f\otimes1_{\bar m}$ on $mY_b\bar m$ has the
same transpose sign, since $J_m^*J_{m^*}=1$.
On the $T_i$-isotypic part with $s_it_b=-1$, its multiplicity
space therefore carries an invertible skew-symmetric form.
Its dimension is even. By reciprocity that dimension is
$\dim\Hom(T_i m,mY_b)$, as required.
\end{proof}

Taking one even simple to be the unit shows that a negative
sign requires an even diagonal throughout its action matrix.
The same argument using only one even corner gives this test in
its regular representation as well. The vanishing signs must be
paired on distinct simples having mutually transposed matrices.
We keep all such choices, including distinct labels with equal
matrices.

\subsection{Detecting a repeated summand}\label{sec:trace}
Even with both actions and the signs, a multiplicity in
\eqref{eq:underlying} can be ambiguous. We give a way to read it
directly from the coproduct. Fix $h$ and put
\[
 E_j=\Hom_{A\text{-}A}(F_h,F_j).
\]
An endomorphism of $F_h$ acts on $E_j$ by precomposition. Two
such operators have commutator $C_j$. Put $\tau_j=\tr(C_j^2)$.

\begin{lemma}\label{lem:commtrace}
If $\tau_h\ne0$, at least one $M_{hb}$ is greater than one.
If just one $b$ has this property, then
$\tau_j/\tau_h=M_{jb}/M_{hb}$.
\end{lemma}
\begin{proof}
In the decomposition
$E_j\simeq\bigoplus_b\Hom(\C^{M_{hb}},\C^{M_{jb}})$
the action is by right multiplication. Each summand consists
of $M_{jb}$ rows with the same action. A commutator vanishes
on rows of length one. Thus when there is a single repeated
constituent, only this constituent contributes to either trace,
with the indicated ratio of row counts.
\end{proof}

Here is a root calculation of both traces. Work with the algebra
of multiplication $\Delta^\dagger$ before transport to a Q-system.
Freeness identifies $E_j$ with $\Hom(T_h,A T_j A)$.
Taking adjoints gives the conjugate space of covectors
$g:A T_j A\to T_h$. For $f:A T_h A\to T_h$ the conjugated
operator on this space is
\begin{equation}\label{eq:pulltrace}
       g\ \longmapsto\
 f(1_A\otimes g\otimes1_A)(\Delta\otimes1_{T_j}\otimes\Delta).
\end{equation}
Indeed, the free bimodule extension of $g^\dagger$ multiplies
the two outside pairs after inserting $g^\dagger$.
This gives \eqref{eq:pulltrace} by taking adjoints. The traces
computed on covectors are conjugates of the original traces.
Their values below are real.

Use $f_\ell$ supported at the root on the path
$(0,a,\ell,h)$ of $Z T_h Z$, with coefficient one in the path
bases of Section~\ref{sec:algebras}. Each of the three factors
there is a line. Take $f_\ell,f_{\ell'}$ for the commutator.
The results for both choices in each of
\eqref{eq:smallroot} and \eqref{eq:s3col} are
\begin{equation}\label{eq:twotraces}
\begin{array}{c|ccc|cc|cc|c|c}
 &a&h&j&\ell&\ell'&\dim E_h&\dim E_j&\tau_h&\tau_j/\tau_h\\\hline
 (\mathrm a)&8&3&9&6&7&7&14&(3663\sqrt{13}-1841013)/262144&3/2\\
 (\mathrm c)&6&1&4&4&5&8&11&335167432\sqrt2-473998328&1
\end{array}
\end{equation}
For clarity, take the elementary covectors on $(A T_j A)(0,h)$.
Only their values in the block $(a,\ell)$ are needed inside
$f_\ell$. Reverse the path used to obtain the basis of
$T_h(a,\ell)$ from its root, reversing both arrows in each pair.
Write $P_W$ for the product of the blocks along this return
path for $W$. Intertwining gives
\[
       g(a,\ell)=(P_{T_h})^{-1}\,g(0,h)P_{A T_j A}.
\]
In each instance $P_{T_h}$ is a nonzero scalar, checked in
\supp{bimodules.gp\#L32}{\texttt{back7}}. Use \eqref{eq:b27tensor}
for the triple product and \eqref{eq:propagate} for the right
coproduct. The left coproduct is already at the root.
The routines \supp{bimodules.gp\#L46}{\texttt{pull7}},
\supp{bimodules.gp\#L68}{\texttt{action7}} and
\supp{bimodules.gp\#L96}{\texttt{traces7}} implement these operations.
The evaluations in \codefile{q10.gp} and \codefile{s3.gp} use
the same fields and reductions as the coassociativity checks.

\begin{figure}[!tbp]
\centering
\href{\assetbase/figures/s3-principal.pdf}{\includegraphics[width=.83\linewidth,height=58mm,keepaspectratio]{figures/s3-principal}}\\[-1pt]
{\small\sffamily\href{\assetbase/figures/s3-principal.svg}{\color{deep}Principal graph $\cdot$ $\Sx5$}}\\[2pt]
{\small\ttfamily 0 12 34 34 135 245 0145 13445}\\[8pt]\href{\assetbase/figures/s3-dual.pdf}{\includegraphics[width=.83\linewidth,height=58mm,keepaspectratio]{figures/s3-dual}}\\[-1pt]
{\small\sffamily\href{\assetbase/figures/s3-dual.svg}{\color{deep}Dual principal graph $\cdot$ $\Sx3$}}\\[2pt]
{\small\ttfamily 0 13 24 125 34 345 0145 13445}
\caption{Index $8+5\sqrt2$. The even involutions are $(2\,3)(4\,5)$ and $(1\,2)$, respectively. Matching odd labels are dual. Each word lists the odd neighbors of an even vertex in label order, with repetition for parallel edges.}\label{fig:s3}
\end{figure}

\subsection{Recovering the products}\label{sec:recover}
We describe the finite enumeration in \codefile{morita.py}.
Its inputs are the simple label $a$ and the starting fusion rules
from Sections~\ref{sec:q4} and~\ref{sec:silverpair}. We give the
bounds since neither the odd rank nor the dual rank is prescribed.

\paragraph{Factoring a Gram matrix.}
Given $G$, find every nonnegative integral $P$ with $PP^t=G$
and no zero column, up to column permutations. In order of
increasing diagonal, breaking ties by the original order,
take a maximal independent set of rows of $G$. The corresponding
rows of $P$ are a basis for its row space. Construct them in
that order. For an existing column try each entry from zero
through the integer square root of the remaining squared length,
respecting the remaining inner products. For identical column
prefixes take entries in decreasing order, allowing ties.
New columns have zero prefix. Their positive entries form a
partition of the residual squared length into squares.
Check all inner products, discarding a partial choice if any
remaining inner product violates Cauchy--Schwarz. At the end
recover each dependent row by its inner products with the basis,
using the inverse principal Gram matrix. Test nonnegativity,
integrality and the full Gram equation. This exhausts the
possibilities since each nonzero column appears on a basis row.

\paragraph{Two successive factorizations.}
Apply this procedure to $BB^t$ in \eqref{eq:oddleft}.
Order the columns lexicographically with the largest first, so
$m_0$ comes first. Their numbers in cases (a), (b), (c) are
$(6)$, $(6)$ and $(6,6,7,7,7,7)$, respectively, one entry per
factorization. In each, the row space of $B$ has codimension
at most one. On it $BH_i=N_i B$ fixes the action, and
$H_{i^*}=H_i^t$ makes the orthogonal complement invariant.
If this complement is spanned by $u$, normalize $u_k=1$.
Then $H_i$ differs from the extension by zero by a multiple of
$uu^t$. Try all integers from zero to the largest row sum of
$N_i$ for $H_i(k,k)$. Indeed this diagonal entry is bounded by
$\rho(H_i)$, and every polynomial annihilating $N_i$ annihilates
$H_i$, by faithfulness of the regular action and the product law.
Keep the nonnegative integral unital solutions of
\eqref{eq:oddleft}. Next apply the Gram procedure to
\eqref{eq:realign} after subtracting the two known outer products
of Lemma~\ref{lem:rearrange}. Check that $H_i K_b=K_b H_i$
for all $i,b$.

\paragraph{Signs and traces.}
Try the dual pairings and signs of Lemma~\ref{lem:rotation},
fixing the unit and the other summand of $\bar m_0m_0$ under
duality. In (a) and (c), row $h$ of \eqref{eq:underlying}
is then either multiplicity free or has just one repeated
entry, equal to two. Apply Lemma~\ref{lem:commtrace} and
\eqref{eq:twotraces}. The repeated label must have multiplicity
three in $F_9$ in (a) and two in $F_4$ in (c). In (b) the
sign test alone leaves one choice.

\paragraph{Ordered products.}
For each pair $i,j$ of dual-side labels solve
\begin{equation}\label{eq:productsolve}
 \sum_k n_k K_k=K_iK_j,\qquad n_0=[i=j^*],
 \qquad n_k\in\Z_{\ge0}.
\end{equation}
There are at most two free coordinates. For any positive entry
of $K_k$, the corresponding entry of $K_i K_j$ divided by it
bounds $n_k$. Enumerate the free integers within these bounds,
solve for the others and check the equations. Join rows by
equating entries in the same orbit of
\[
 T_{ijk}=[Y_iY_j:Y_{k^*}]=T_{jki}=T_{k^*j^*i^*}.
\]
Test the unit and all associativity equations on each complete
table. The successive counts are
\begin{equation}\label{eq:actioncounts}
\begin{array}{c|rr|rr|r|rr}
 & (B,H)&(B,H,K)&\text{signs}&\text{after traces}
 &\text{free}&\text{joined}&\text{associative}\\\hline
 (\mathrm a)&1&5&3&1&2&91&5\\
 (\mathrm b)&2&8&1&1&0&1&1\\
 (\mathrm c)&2&4&4&2&1&2&2
\end{array}
\end{equation}
The free column gives the number of free coordinates in
one product. The other columns count surviving choices, retaining
the labels produced by the Gram procedure.

\paragraph{The five associative tables in (a).}
Every label is self-dual, hence each table is commutative.
For the regular matrices $L_i$ the characteristic polynomial
of $\sum_i L_i^t L_i$ has the formal codegrees as roots
\cite[Remark~2.11]{Ostrik}. All five have the factor
\[
 (x^2-4680x+16848)(x-4)(x-36)(x-9)^2 .
\]
For two the remaining factor is $(x-5)(x-45)$. The global dimension
$D=2340+648\sqrt{13}$ is that of $\mathcal U$, by Morita
invariance. For a spherical fusion category $D/5$ would be an
algebraic integer \cite[Theorem~2.13]{Ostrik}. Its norm is
$16848/25$, a contradiction. For two others the remaining factor
is $x^2-26x+117$. It is irreducible and $117\nmid 26^2$,
contrary to the $d$-number property of formal codegrees
\cite[Theorem~1.2 and Lemma~2.7]{OstrikD}. This leaves a
single table with remaining factor $(x-9)^2$.

\paragraph{The two labelings in (c).}
On the principal side the permutation $(2\,3)(4\,5)$ is
duality, a based automorphism fixing $X_6$. Together with
$(1\,2)(3\,4)$ on the odd labels and the identity on the dual
side it carries $B,H,K$ for one choice to those for the other.
The two dual tables agree entry by entry. These are comparisons
of based data. They require no categorical lift of a permutation.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:three}]
The constructions give actual bimodule categories, so at least
one of the possibilities in each enumeration occurs. We have
shown that each has only one outcome up to relabeling.
In the labels of Appendix~\ref{sec:tables}, the summand of
$\bar m_0m_0$ other than the unit is $Y_2,Y_6,Y_6$ in (a), (b),
(c), respectively. Equations \eqref{eq:oddleft} and
\eqref{eq:dualinc} give Figures~\ref{fig:q10}--\ref{fig:s3}.
All three have six odd vertices and eight dual even vertices.
The ordered products obtained from \eqref{eq:productsolve}
are the last three tables of the appendix. For example,
in (b) the coefficients of $Y_4$ in $Y_2 Y_3$ and $Y_3 Y_2$
are one and two. Since a noncommutative semisimple complex
algebra of dimension eight has a two-dimensional simple module,
this also proves the representation assertion of
Section~\ref{sec:algebras}. The complete actions and restrictions
are in \codefile{actions.json}.
\end{proof}

\section{Indices and comparison of the even parts}\label{sec:indices}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The first four constructions satisfy Lemma~\ref{lem:test}. Reading the even
rows of $L_p$ gives $D_p$ in each shading. For $\Bxx$, swap rows
$5,6$ of $H$ on the principal side and keep $H$ on the dual side.
For $\Qx$ the matrices are $H,\tau G$, for $\Sx1,\Sx5$ they are
$U,\tau V$, and for $\Sx4$ both are $A$. By \eqref{eq:root}, odd duality
preserves labels in the first three cases and acts by $(2\,3)(4\,5)$
in the fourth. This gives Figures~\ref{fig:b}--\ref{fig:d}.
Theorem~\ref{thm:three} gives Figures~\ref{fig:q10}--\ref{fig:s3}
with $D_0=B$ and $D_1=D$ in the notation of Section~\ref{sec:dualactions}.

Direct multiplication gives the following characteristic polynomials
of $D_p D_p^{\mathsf T}$ after removing powers of $x$.
\[
\begin{array}{c|l}
\Bxx\text{ (both)} &(x-1)^2(x-2)(x^3-10x^2+24x-8)\\
\Qx &(x-1)(x-2)(x-3)^2(x^2-8x+3)\\
\text{rank 12 opposite} &(x-1)(x-2)^2(x-3)^3(x^2-8x+3)\\
\Sx1,\Sx5 &(x-1)^2(x^2-4x+2)(x^2-8x+14)\\
\Sx4\text{ (both)} &(x-1)^2(x^2-6x+1)(x^2-22x+49)\\
\text{Fig.~\ref{fig:q10}, principal}&(x-1)(x-3)^3(x^2-24x+27)\\
\text{Fig.~\ref{fig:q10}, dual}&(x-1)(x-3)^2(x^2-24x+27)\\
\text{Fig.~\ref{fig:q17}, both}&(x-2)^3(x^2-38x+36)\\
\text{Fig.~\ref{fig:s3}, both}&(x-2)^2(x^2-4x+2)(x^2-16x+14)
\end{array}
\]
For the cubic, put $x=4+2u$ and use
$u^3+u^2-2u-1=0$ for $u=2\cos(2\pi/7)$. The other
two roots of the cubic in $u$ are $2\cos(4\pi/7)$ and
$2\cos(6\pi/7)$. The largest $x$ is $8\cos^2(\pi/7)$.
The remaining largest roots follow from the quadratic formula.
The reconstruction in Section~\ref{sec:criterion} now gives the
seven inclusions and their indices.

By definition, $r$-supertransitivity means that the $r$-box spaces
$P_{r,\pm}$ coincide with their Temperley--Lieb subspaces
\cite[Definition~3.2.1]{Jones}. For our graphs the largest such $r$
is the depth of the first branch point
\cite[Definition~2.2]{MS}. Counting edges from the root in
Figures~\ref{fig:b}--\ref{fig:d} gives $5,4,5,1$ in order, in both
shadings. The first branch points have degrees $4,3,4,3$, respectively.
In Figures~\ref{fig:q10}--\ref{fig:s3} the first branch is at
depth two on both sides, as also follows from the box dimensions
in Section~\ref{sec:algebras}.
Indeed the $n$-box dimension counts closed walks of length $2n$
from the root, by summing squares of the numbers of paths of length
$n$ to each vertex. Up to the first branch depth these are the
walks on a half-line, counted by the Catalan number
$\binom{2n}{n}/(n+1)$. This is the Temperley--Lieb dimension
since the index exceeds four. At the next depth there is more than
one continuation of the outward path, so the dimension is strictly
larger. Equality at any later depth would imply equality here
by capping off the extra strands.

The largest fusion coefficients in the two tables of
Appendix~\ref{sec:tables}, read across, are
$27,16,4,10,10$ and $10,17,10$. For maximum ten the numbers
of self-dual labels and of labels $i$ with $N_{ii}^i=0$ are
\[
\begin{array}{c|rrrr}
     &\Qa&\Sx3&\Sx4&\Sx5\\\hline
 \#\{i:i=i^*\}&8&6&4&4\\
 \#\{i:N_{ii}^i=0\}&0&2&1&2
\end{array}
\]
All three statistics are invariant under based isomorphisms.
Thus the eight rings are pairwise nonisomorphic, and their
realizations are pairwise tensor inequivalent.
\end{proof}

\begin{corollary}\label{cor:morita}
For the models constructed here there are the following two
families of categorically Morita equivalent fusion categories.
The middle column names the categories by their based rings,
with $\mathcal U$ also included in the first family.
\[
\begin{array}{c|c|c}
 \text{Figures}&\text{Even parts}&\text{Global dimension}\\\hline
 \ref{fig:q},\ref{fig:q10},\ref{fig:q17}
   &\Qx,\ \mathcal U,\ \Qa,\ \Qn&2340+648\sqrt{13}\\
 \ref{fig:s},\ref{fig:s3}
   &\Sx1,\ \Sx5,\ \Sx3&560+392\sqrt2
\end{array}
\]
Within each row the Drinfeld centers are braided equivalent.
In either common center there are three Lagrangian algebras
whose categories of modules have the three indicated rank-eight
rings. The two rows belong to distinct Morita classes.
\end{corollary}
\begin{proof}
The two diagonal corners of an indecomposable multifusion
category are categorically Morita equivalent, with the intervening
corner providing the equivalence \cite[Proposition~7.17.5]{EGNO}.
For Figure~\ref{fig:q} this connects the model of $\Qx$
to $\mathcal U$. The same category $\mathcal U$ is the
starting corner in both parts (a) and (b) of
Theorem~\ref{thm:three}. Likewise the second corner in
Figure~\ref{fig:s} is the starting one in part (c).
This proves both assertions about Morita equivalence for the
specific models, for every choice of algebra constructed above.

Morita equivalence induces a braided equivalence of centers
\cite[Theorem~3.1]{ENOW}. Transport the image of the unit
under the right adjoint of each forgetful functor to the common
center. It is a Lagrangian algebra, and its category of modules
recovers the corresponding fusion category
\cite[Proposition~4.4]{DMNO}. The three rank-eight categories
have distinct rings, so these algebras remain distinct even up
to braided autoequivalence. Finally the sums of the squared
dimensions in \eqref{eq:startdims} give the two displayed
dimensions. These are Frobenius--Perron dimensions by unitarity. They are Morita invariants, since the Frobenius--Perron dimension
of the center is the square of that of the category
\cite[Theorem~7.16.6 and Corollary~7.16.7]{EGNO}.
\end{proof}

\newpage
\begin{proposition}\label{prop:classes}
The eight rank-eight based rings in Theorem~\ref{thm:main} are
realized here in exactly four Morita classes. The two triples in
Corollary~\ref{cor:morita} are two classes among these models.
The remaining two are represented by $\Bxx$ and $\Sx4$.
\end{proposition}
\begin{proof}
Two occurrences of the same ring in Figures~\ref{fig:b}
or~\ref{fig:d} give Morita equivalent categories since they are
opposite corners. For $\Bxx$ the positive dimension vector
normalized at the unit lies in $\Q(8\cos^2(\pi/7))$, by the
simple Perron eigenvalue of the principal Gram matrix.
Thus the global dimension belongs to a cubic field. It cannot
equal either irrational quadratic dimension in
Corollary~\ref{cor:morita}.

The rings $\Sx4$ and $\Sx5$ have the same dimension vector and
the same self-dual labels $0,1,6,7$. To separate their models
use the Morita invariant of a unitary fusion category
$\cA$ of global dimension $D$ given by
\begin{equation}\label{eq:moritanum}
 \sum_{X\in\Irr(\cA)}\nu(X)\dim X
  =\frac1D\sum_{Z\in\Irr(\mathcal Z(\cA))}
                    \theta_Z^2(\dim Z)^2 .
\end{equation}
Indeed multiply the center formula for the second indicator
\cite[Theorem~4.1]{NS} by $\dim X$ and sum over $X$.
By adjunction the multiplicities of $Z$ in the inductions,
weighted by $\dim X$, sum to $\dim Z$. The braided equivalence
of centers preserves the positive spherical structure by
uniqueness \cite[Proposition~8.23]{ENO}, hence also the twist.

In case (c) both surviving choices in \eqref{eq:actioncounts}
have $(s_i)=(1,1,0,0,0,0,1,1)$ on the $\Sx5$ side.
The invariant there is $22+14\sqrt2$. For $\Sx4$ it is
enough to check the sign of $X_1$. We give this check since a
sign chosen for the generating odd cup need not by itself
determine the sign of an even simple.

For a self-dual simple $X$ and $0\ne w:\one\to X^2$ one has
\[
 \frac{(w^\dagger\otimes1)(1\otimes w)}{w^\dagger w}
                  =\frac{\nu(X)}{\dim X}1_X .
\]
To see this, identify the dual with $X$ by a unitary
isomorphism. The two standard cups have squared norm $\dim X$
and differ by the pivotal transpose sign. Apply a triangle
identity and use that the cup space is one-dimensional.
For $X=X_1$ normalize the root component of $w$ to one
in the path basis on $(0,1,0)$. In the quotient the squared
norm of this vector cancels, leaving the coefficient of
$(1,0,1)$ in $w(1,1)$. Write $e$ for the unique auxiliary
arrow $0\to1$. Intertwining the unit block $(e,e)$ gives
\[
 A_X(e,\bar e)A_X(\bar e,e)
       =1\cdot\frac{\sqrt2-3}{7}=-\frac1{3+\sqrt2}.
\]
Both factors act between lines. The equality follows by
multiplying the two indicated entries of the simple matrix
in Section~\ref{sec:silverfourth}, checked in
\codefile{sign.gp}. Thus $\nu(X_1)=-1$, and the left side
of \eqref{eq:moritanum} is at most $16+12\sqrt2$.
This separates the two classes.
\end{proof}

The four classes pertain to these models. The comparison does
not require uniqueness of categorification for any of the rings.

\clearpage
\appendix
\section{Fusion rules}\label{sec:tables}
Use $X_0=\one$ and write $N_{ij}^k=[X_i X_j:X_k]$.
We record $T_{ijk}=N_{ij}^{k^*}$, the multiplicity of $\one$ in
$X_i X_j X_k$. A row $ij$ lists $T_{ijj},T_{ij,j+1},\ldots,T_{ij7}$.
At the unit use $T_{0jk}=[j=k^*]$ and cyclic symmetry.
In each commutative ring the tensor is symmetric in all indices,
so one sorts $(i,j,k^*)$ to read $N_{ij}^k$. For example the
first entry of row $11$ for $\Bxx$ gives $N_{11}^{1}=27$.
The rule for $\Qn$ is given with its table on the next page.

\begin{center}
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.02}
\resizebox{.96\linewidth}{!}{$
\begin{array}{c|ccccc}
 ij&\Bxx&\Qx&\Sx1&\Sx5&\Sx4\\
 *&(5\,6)&\mathrm{id}&(6\,7)&(2\,3)(4\,5)&(2\,3)(4\,5)\\
 \max N & 27 & 16 & 4 & 10 & 10\\\hline
11 & 27,17,13,10,5,5,3 & 1,0,0,0,1,0,0 & 0,0,1,0,0,0,0 & 1,0,0,0,0,1,0 & 0,1,1,0,0,0,0\\
12 & 11,8,7,3,3,2 & 0,1,0,0,1,0 & 0,0,0,1,0,0 & 1,1,0,0,0,1 & 0,0,0,0,1,1\\
13 & 6,5,2,2,1 & 0,0,0,1,0 & 0,0,0,1,1 & 1,0,0,0,1 & 0,0,0,1,1\\
14 & 4,2,2,1 & 1,0,0,1 & 0,1,1,1 & 1,0,1,1 & 1,0,1,1\\
15 & 1,1,1 & 2,2,2 & 0,1,1 & 1,1,1 & 1,1,1\\
16 & 1,1 & 2,2 & 1,0 & 1,1 & 0,1\\
17 & 0 & 3 & 1 & 2 & 2\\\hline
22 & 7,5,4,2,2,1 & 1,0,0,1,0,0 & 1,0,1,0,0,0 & 1,0,1,1,2,1 & 2,1,1,1,1,1\\
23 & 4,3,2,2,1 & 0,0,0,1,0 & 0,1,0,1,1 & 0,1,1,1,2 & 1,1,1,0,2\\
24 & 2,1,1,1 & 1,0,0,1 & 1,0,1,1 & 1,1,1,2 & 1,1,1,2\\
25 & 0,1,0 & 2,2,2 & 2,1,1 & 1,1,2 & 1,1,2\\
26 & 0,0 & 2,2 & 1,1 & 1,3 & 2,3\\
27 & 0 & 3 & 1 & 4 & 4\\\hline
33 & 3,2,1,1,1 & 1,0,1,0,0 & 2,2,2,1,1 & 1,1,1,2,1 & 2,1,1,1,1\\
34 & 2,1,1,1 & 1,0,0,1 & 2,2,2,2 & 1,1,1,2 & 1,1,1,2\\
35 & 1,0,0 & 2,2,2 & 3,2,2 & 1,1,2 & 1,1,2\\
36 & 1,0 & 2,2 & 3,3 & 1,3 & 2,3\\
37 & 1 & 3 & 3 & 4 & 4\\\hline
44 & 2,1,1,0 & 0,0,1,0 & 3,2,3,3 & 2,1,1,2 & 2,1,1,2\\
45 & 0,0,0 & 2,2,3 & 4,3,3 & 1,2,2 & 1,2,2\\
46 & 0,0 & 2,3 & 4,3 & 2,3 & 2,3\\
47 & 0 & 2 & 4 & 5 & 5\\\hline
55 & 1,0,0 & 10,10,12 & 2,3,3 & 2,1,2 & 2,1,2\\
56 & 0,0 & 11,12 & 4,4 & 2,3 & 2,3\\
57 & 0 & 14 & 4 & 5 & 5\\\hline
66 & 1,0 & 11,12 & 3,4 & 3,4 & 2,4\\
67 & 0 & 15 & 4 & 6 & 6\\\hline
77 & 1 & 16 & 3 & 10 & 10\\
\end{array}$}
\end{center}

\clearpage
\subsection*{The three dual rings of Theorem~\ref{thm:three}}\label{sec:newtables}
Here $X_i$ denotes the dual simple $Y_i$ of Section~\ref{sec:dualactions}.
For $\Qn$ only cyclic permutations are automatic. For distinct
positive $i<j<k$ the main table gives $T_{ijk}$. The reverse value
$T_{ikj}$ is the same except in the following eight places.
\begin{center}
$\begin{array}{c|rrrrrrrr}
 ijk & 234 & 235 & 245 & 246 & 256 & 345 & 346 & 356\\\hline
 T_{ikj} & 1 & 2 & 2 & 2 & 3 & 1 & 3 & 2
\end{array}$
\end{center}
Thus in $\Qn$ one has $N_{23}^{4}=T_{235}=1$ and
$N_{32}^{4}=T_{325}=T_{253}=2$. With a repeated index
cyclic permutations already cover all orders.

\begin{center}
\setlength{\arraycolsep}{13pt}
\renewcommand{\arraystretch}{1.065}
$\begin{array}{c|ccc}
 ij&\Qa&\Qn&\Sx3\\
 *&\mathrm{id}&(4\,5)&(1\,2)\\
 \max N & 10 & 17 & 10\\\hline
11 & 2,1,1,1,0,1,2 & 1,0,0,1,1,1,2 & 1,0,1,1,0,0,1\\
12 & 2,2,2,1,2,2 & 1,1,1,1,2,2 & 0,0,1,0,1,1\\
13 & 2,2,1,2,2 & 1,1,1,2,2 & 0,0,1,1,1\\
14 & 2,1,2,2 & 1,1,2,2 & 0,1,1,1\\
15 & 2,3,3 & 1,2,2 & 1,1,2\\
16 & 4,4 & 4,4 & 1,2\\
17 & 4 & 6 & 3\\\hline
22 & 3,2,2,2,4,3 & 2,1,1,1,2,3 & 1,1,1,0,0,1\\
23 & 2,3,2,3,4 & 1,2,1,2,3 & 0,0,1,1,1\\
24 & 2,2,3,4 & 1,1,3,3 & 0,1,1,1\\
25 & 3,4,4 & 1,2,3 & 1,1,2\\
26 & 6,6 & 5,6 & 1,2\\
27 & 6 & 7 & 3\\\hline
33 & 3,2,2,4,3 & 2,1,1,2,3 & 2,0,0,2,1\\
34 & 2,2,3,4 & 1,2,2,3 & 2,1,0,2\\
35 & 3,4,4 & 1,3,3 & 2,1,2\\
36 & 6,6 & 5,6 & 2,2\\
37 & 6 & 7 & 4\\\hline
44 & 3,2,4,3 & 2,1,3,3 & 1,0,1,2\\
45 & 3,4,4 & 1,3,3 & 2,2,2\\
46 & 6,6 & 5,6 & 1,3\\
47 & 6 & 8 & 4\\\hline
55 & 2,3,4 & 2,3,3 & 2,2,3\\
56 & 6,6 & 5,6 & 2,4\\
57 & 6 & 8 & 6\\\hline
66 & 9,9 & 10,12 & 3,4\\
67 & 10 & 15 & 6\\\hline
77 & 10 & 17 & 10\\
\end{array}$
\end{center}

\clearpage
\section*{Acknowledgments}
\markboth{Acknowledgments and references}{}
The four path constructions and the algebras on $\one+U_8$
and $\one+X_6$ originate in my paper
\href{https://hexagonmath.org/2612.04377v1}{\emph{Grothendieck rings of
complex fusion categories: rank 8}, v1},
\href{https://hexagonmath.org/pdf/2612.04377v1\#page=884}{\S184},
\href{https://hexagonmath.org/pdf/2612.04377v1\#page=965}{\S208},
\href{https://hexagonmath.org/pdf/2612.04377v1\#page=969}{\S209},
\href{https://hexagonmath.org/pdf/2612.04377v1\#page=998}{\S217},
\href{https://hexagonmath.org/pdf/2612.04377v1\#page=1000}{\S218} and
\href{https://hexagonmath.org/pdf/2612.04377v1\#page=1002}{\S219}.
The construction on $\one+U_7$ and its original analysis appear
in the \href{https://hexagonmath.org/2612.04377v3}{joint version
with Kai Wang, v3},
\href{https://hexagonmath.org/pdf/2612.04377v3\#page=1015}{\S\S209.5--209.6}.
This material is adapted under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The National Natural Science Foundation of China supported this work
(Grant~12471031).

\par\medskip
{\small\noindent\textsc{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}\par
\noindent\emph{Email address:} \href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}\par}
\end{document}